\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}

\theoremstyle{definition}
\newtheorem{example}{Example}

\theoremstyle{remark}

\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\perm}{perm}
\DeclareMathOperator{\chow}{ChowRank}
\DeclareMathOperator{\Diff}{Diff}
\DeclareMathOperator{\Seg}{Seg}
\DeclareMathOperator{\rowspan}{rowspan}

\newcommand{\bchow}{\underline{\operatorname{ChowRank}}}
\newcommand{\bwr}{\underline{\operatorname{WR}}}
\newcommand{\br}{\underline{R}}
\newcommand{\AAf}{\mathbb{A}}
\newcommand{\KK}{\overline{K}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\GG}{\mathbb{G}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\BB}{\mathcal{B}}
\newcommand{\CCc}{\mathcal{C}}
\newcommand{\DD}{\mathcal{D}}
\newcommand{\EE}{\mathcal{E}}
\newcommand{\MM}{\mathcal{M}}
\newcommand{\TT}{\mathcal{T}}
\newcommand{\UU}{\mathcal{U}}
\newcommand{\mm}{\mathfrak{m}}
\newcommand{\eps}{\varepsilon}
\newcommand{\arxivlink}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\hypersetup{
  pdftitle={The Border Chow and Tensor Ranks of the 4x4 and 5x5 Permanents},
  pdfauthor={Rongyu Xu},
  bookmarksnumbered=true
}

\setlist[enumerate]{leftmargin=*,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=*,itemsep=2pt,topsep=3pt}
\begin{document}

\begin{center}
{\LARGE\bfseries The Border Chow and Tensor Ranks\\[3pt]
of the \(4\times 4\) and \(5\times 5\) Permanents\par}
\medskip
{\large Rongyu Xu\par}
\smallskip
{\small Johns Hopkins University \textperiodcentered{} \texttt{rxu37@jh.edu} \textperiodcentered{} ORCID: \href{https://orcid.org/0009-0000-1463-0386}{0009-0000-1463-0386}\par}
\smallskip
{\small 17 December 2026 \textperiodcentered{} License: \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}\par}
\end{center}

\begin{abstract}
Let \(K\) be an arbitrary field of characteristic zero, let \(P_n=\operatorname{perm}_n\)
be the permanent of an \(n\times n\) matrix of indeterminates, and let
\(T_n\in(K^n)^{\otimes n}\) be the associated multilinear permanent tensor.
Glynn's signed polarization writes \(P_n\) over \(K\) as a sum of \(2^{n-1}\)
products of \(n\) linear forms, whereas middle-layer catalecticant flattenings
prove only the border Chow rank lower bound
\(\underline{\operatorname{ChowRank}}_K(P_n)\ge\binom{n}{\lfloor n/2\rfloor}\)
(\(6\) at \(n=4\) and \(10\) at \(n=5\)). We establish equality across all four
exact and border Chow and multilinear tensor ranks at orders four and five:
\(\underline{\operatorname{ChowRank}}_K(P_4)=\operatorname{ChowRank}_K(P_4)=\underline{R}_K(T_4)=R_K(T_4)=8\)
and
\(\underline{\operatorname{ChowRank}}_K(P_5)=\operatorname{ChowRank}_K(P_5)=\underline{R}_K(T_5)=R_K(T_5)=16\)
(recovering \(4\) at \(n=3\)), allowing arbitrary row-and-column factor mixing,
repeated or proportional factors, collapsing limit planes, and unbounded pole
orders. At \(n=4\), a computer-free bilateral Grassmannian projection of the
\((2,2)\)-polarization modulo symmetric squares of two \(4\)-planes forces rank
at least \(34>30\) (with the unilateral \((1,2)\) version recovering \(n=3\)).
At \(n=5\), where single-plane projection stalls, one torus-fixed discrete
valuation arc combines pole-immune batch complementarity, an exhaustive ten-cell
two-plane sieve, and unsaturated local Artinian plane algebras to force opposing
bounds \(60\) and \(50\) on a \(10\)-summand batch's cubic subpermanent hit
dimension.
\end{abstract}


\section{Introduction and Main Results}

\subsection{Statements of the main results}

Let \(K\) be a field of characteristic zero with algebraic closure \(\KK\), and
let \(V=\Span_K\{x_{ij}:0\le i,j<n\}\cong K^{n\times n}\) be the
\(n^2\)-dimensional space of homogeneous linear forms in the entries of an
\(n\times n\) matrix \(X=(x_{ij})\). The permanent
\[
  P_n = \perm_n(X) = \sum_{\pi\in S_n}\prod_{j=0}^{n-1} x_{\pi(j),j} \in S^n V
\]
can be expressed over \(\QQ\subseteq K\) as a sum of \(G_n:=2^{n-1}\) products
of \(n\) column-pure linear forms by Glynn's signed polarization
identity~\cite{Glynn}:
\begin{equation}\label{eq:glynn}
  P_n = \frac{1}{2^{n-1}}
  \sum_{\substack{s\in\{1,-1\}^n\\ s_0=1}}
  \left(\prod_{i=0}^{n-1} s_i\right)
  \prod_{j=0}^{n-1}\left(\sum_{i=0}^{n-1} s_i x_{ij}\right).
\end{equation}
The \emph{ordinary exact Chow rank} (or \emph{product rank}) \(\chow_K(F)\) of a
nonzero homogeneous polynomial \(F\in S^n V\) is the smallest integer \(m\ge 1\)
such that
\[
  F = \sum_{r=1}^m \prod_{q=1}^n \ell_{r,q}
\]
for linear forms \(\ell_{r,q}\in V\), with scalar weights absorbed into
\(\ell_{r,1}\) and no restriction on row or column mixing, repeated factors,
proportionality, or linear dependence.

Over \(\KK\), let \(\Sigma_m^0\subset S^n(V_{\KK})\) denote the image of the
polynomial sum map \((V_{\KK})^{m\times n}\to S^n(V_{\KK})\), and let
\(\Sigma_m:=\overline{\Sigma_m^0}\) be its Zariski closure, namely the affine
cone over the \(m\)-th secant variety \(\sigma_m(\mathrm{Ch}_n(V_{\KK}))\) of
the projective \emph{Chow variety} \(\mathrm{Ch}_n(V_{\KK})\subseteq\PP(S^n V_{\KK})\)
of completely decomposable \(n\)-ics (with \(\Sigma_0:=\{0\}\)). The \emph{geometric border Chow rank} of
\(F\in S^n V\) is
\[
  \bchow_K(F) := \min\big\{m\ge 0 : F\in\Sigma_m\big\}.
\]
Because the parametrization map and \(P_n\) are defined over \(\QQ\), the
integer \(B_n:=\bchow_K(P_n)\) depends only on \(n\) across all
characteristic-zero fields \(K\). Any lower bound on \(B_n\) rules out rational
or formal Laurent degenerations to \(P_n\) of shorter length, even when
individual summands carry arbitrarily high-order poles that cancel in the sum.

The Chow model sits alongside both symmetric Waring decompositions and
column-separated multilinear tensor decompositions. Write \(\bwr_K(F)\) for the
border Waring rank of \(F\in S^n V\) (the least \(m\) with \([F]\) in the
\(m\)-th secant variety of the Veronese variety \(\nu_n(\PP(V_{\KK}))\)), and
let
\[
  T_n = \sum_{\pi\in S_n} e_{\pi(0)}\otimes\cdots\otimes e_{\pi(n-1)}
  \in (K^n)^{\otimes n}
\]
be the multilinear permanent tensor, with ordinary tensor rank \(R_K(T_n)\) over
\(K\) and border tensor rank \(\br_K(T_n)\) over \(\KK\). The four permanent
invariants and border Waring rank are linked by a canonical hierarchy.

\begin{proposition}[Rank hierarchy]\label{prop:hierarchy}
For every integer \(n\ge 2\) and every field \(K\) of characteristic zero,
\begin{equation}\label{eq:hierarchy}
\begin{aligned}
  \left\lceil\frac{\bwr_K(P_n)}{2^{n-1}}\right\rceil
  \le \bchow_K(P_n)
  &\le \min\big\{\chow_K(P_n),\,\br_K(T_n)\big\} \\
  &\le \max\big\{\chow_K(P_n),\,\br_K(T_n)\big\}
  \le R_K(T_n)
  \le 2^{n-1}.
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
For any linear forms \(\ell_0,\dots,\ell_{n-1}\in V_{\KK}\), expanding the sign
sum over \(\eps\in\{1,-1\}^n\) with \(\eps_0=1\) cancels every monomial in
which some \(\ell_q\) (\(q\ge 1\)) occurs with even exponent; since any total
degree-\(n\) monomial with all \(n-1\) exponents on \(\ell_1,\dots,\ell_{n-1}\)
odd has parity \(n-1\) on those variables and therefore forces an odd (hence
nonzero) exponent on \(\ell_0\) as well, only \(\ell_0\cdots\ell_{n-1}\)
survives, yielding the polarization identity
\[
  \prod_{q=0}^{n-1}\ell_q = \frac{1}{2^{n-1}\,n!}
  \sum_{\substack{\eps\in\{1,-1\}^n\\ \eps_0=1}}
  \left(\prod_{q=0}^{n-1}\eps_q\right)\left(\sum_{q=0}^{n-1}\eps_q\ell_q\right)^n.
\]
Hence \(\mathrm{Ch}_n(V_{\KK})\subseteq\sigma_{2^{n-1}}(\nu_n)\), giving
\[
  \sigma_m(\mathrm{Ch}_n(V_{\KK}))
  \subseteq \sigma_{m\cdot 2^{n-1}}(\nu_n)
\]
and therefore \(\bwr_K(P_n)\le 2^{n-1}\bchow_K(P_n)\), establishing the leftmost
inequality of~\eqref{eq:hierarchy}.

Next, define the linear map \(\Theta:(K^n)^{\otimes n}\to S^n V\) on pure
tensors by
\begin{equation}\label{eq:theta}
  \Theta(a^{(0)}\otimes\cdots\otimes a^{(n-1)})
  = \prod_{j=0}^{n-1}\left(\sum_{i=0}^{n-1} a^{(j)}_i x_{ij}\right).
\end{equation}
Because \(\Theta\) sends the standard basis tensors
\(e_{i_0}\otimes\cdots\otimes e_{i_{n-1}}\) to pairwise distinct
column-transversal monomials \(\prod_{j=0}^{n-1}x_{i_j,j}\), it is injective,
maps decomposable tensors into \(\Sigma_1^0\), and satisfies \(\Theta(T_n)=P_n\).
Hence \(\Theta\) induces a closed projective linear embedding sending the Segre
variety \(\Seg=\Seg((\PP^{n-1})^n)\) into \(\mathrm{Ch}_n(V_{\KK})\). Applying
\(\Theta\) to exact decompositions yields \(\chow_K(P_n)\le R_K(T_n)\),
passing to Zariski closures directly gives
\(\bchow_K(P_n)\le\chow_K(P_n)\) and \(\br_K(T_n)\le R_K(T_n)\), and
\(\Theta(\sigma_m(\Seg))\subseteq\sigma_m(\mathrm{Ch}_n(V_{\KK}))\) yields
\(\bchow_K(P_n)\le\br_K(T_n)\). Finally, Glynn's identity~\eqref{eq:glynn}
lifts directly to the column-separated tensor expansion
\(T_n=2^{1-n}\sum_s(\prod_i s_i)s^{\otimes n}\), giving \(R_K(T_n)\le 2^{n-1}\).
\end{proof}

Notice the direction of \(\Theta\) in~\eqref{eq:theta} and~\eqref{eq:hierarchy}: a lower bound on
tensor rank or border tensor rank restricts only column-separated products and
implies nothing about unrestricted mixed Chow decompositions, whereas a border
Chow rank lower bound \(B_n\ge 2^{n-1}\) simultaneously locks all four exact
and border invariants at \(2^{n-1}\).

Classical determinantal methods stall well below \(2^{n-1}\) already at
\(n=4\). At \(n=2\), \(P_2=x_{00}x_{11}+x_{01}x_{10}\) is a nondegenerate
quadric of rank \(4\) (while a product of two linear forms has rank at most
\(2\)), so \(B_2=\chow_K(P_2)=2\). At \(n=3\), Ilten and
Teitler~\cite{IltenTeitler} proved over \(\CC\) that
\(\bchow_{\CC}(P_3)=\chow_{\CC}(P_3)=4\), together with the general bound
\(\bchow(P_n)\ge n+1\) for \(n\ge 3\) (giving only \(5\) at \(n=4\) and \(6\)
at \(n=5\)). Comparing all partial derivatives yields
\(\dim\Diff(P_n)=\binom{2n}{n}\) against at most \(2^n\) per product
(Nisan--Wigderson~\cite{NisanWigderson}; Shafiei~\cite{Shafiei}), giving
\(B_n\ge\lceil\binom{2n}{n}/2^n\rceil\) (\(5\) at \(n=4\), \(8\) at \(n=5\)).
Middle-layer catalecticants (Guan~\cite{GuanFlattening};
Landsberg~\cite[Section~7.2]{LandsbergBook}) improve this to
\(B_n\ge\binom{n}{\lfloor n/2\rfloor}\), standing at \(6\) for \(n=4\) and
\(10\) for \(n=5\) (compare also Farnsworth~\cite{Farnsworth} and
Guan~\cite{GuanChow}). On the multilinear tensor side, Han, Ju, and
Kim~\cite{HanJuKim} proved \(\br_K(T_4)=8\) and \(\br_K(T_5)\in\{15,16\}\) via
recursive Koszul flattenings, and Han and Song~\cite{HanSong} proved the exact
tensor rank equality \(R_K(T_5)=16\). Our main theorem settles both order four
and order five across all four Chow and tensor rank notions over every field of
characteristic zero.

\begin{theorem}[Exact and border Chow and tensor ranks at \(n=3,4,5\)]\label{thm:main}
For every field \(K\) of characteristic zero,
\begin{align}
  \bchow_K(P_3) = \chow_K(P_3) &= \br_K(T_3) = R_K(T_3) = 4, \label{eq:p3eq4}\\
  \bchow_K(P_4) = \chow_K(P_4) &= \br_K(T_4) = R_K(T_4) = 8, \label{eq:p4eq8}\\
  \bchow_K(P_5) = \chow_K(P_5) &= \br_K(T_5) = R_K(T_5) = 16. \label{eq:p5eq16}
\end{align}
\end{theorem}

Theorem~\ref{thm:main} uses no external tensor lower bound, no ordinary Chow
rank lower bound, no assumption of non-collapsing limits, and no bound on pole
orders along degenerating arcs. By Proposition~\ref{prop:hierarchy}, proving
\(\bchow_K(P_n)\ge 2^{n-1}\) for \(n=3,4,5\) immediately yields all twelve
equalities in~\eqref{eq:p3eq4}--\eqref{eq:p5eq16}.

\subsection{Why bilateral projection closes \texorpdfstring{\(n=4\)}{n=4} and why \texorpdfstring{\(n=5\)}{n=5} demands a new mechanism}

The contrast between \(n=4\) and \(n=5\) illustrates the geometry of secant
varieties of Chow varieties cleanly.

At \(n=4\), the \((2,2)\)-polarization of a single product
\(F_r=\ell_{r,1}\ell_{r,2}\ell_{r,3}\ell_{r,4}\) has rank at most
\(\binom{4}{2}=6\), whereas the \((2,2)\)-polarization of \(P_4\) has rank
\(\binom{4}{2}^2=36\). The unprojected catalecticant ratio \(36/6=6\) leaves
no slack against a seven-term sum (\(7\cdot 6=42>36\)). However, in any sum
\(F=\sum_{r=1}^7 F_r\), the linear factors of \(F_1\) span a subspace contained
in some \(4\)-plane \(U\in\Gr(4,V_{\KK})\), and those of \(F_2\) lie in some
\(4\)-plane \(U'\in\Gr(4,V_{\KK})\). Projecting the left tensor factor modulo
\(S^2 U\) annihilates \(F_1\) identically, and projecting the right factor
modulo \(S^2 U'\) annihilates \(F_2\) identically, dropping the combined rank
of the remaining five summands to at most \(5\cdot 6=30\). Because
\(\Gr(4,V_{\KK})\times\Gr(4,V_{\KK})\) is projective (hence proper), the locus
of forms admitting such a rank-\(\le 30\) bilateral projection is Zariski
closed and therefore contains \(\sigma_7(\mathrm{Ch}_4(V_{\KK}))\). On the
other hand, a short \(2\times 2\) subpermanent restriction argument
(Lemma~\ref{lem:subperm-plane}) shows that \(S^2 U\) meets the
\(36\)-dimensional space \(W_2(P_4)\) of \(2\times 2\) subpermanents in
dimension at most \(1\), so \(P_4\) retains projected rank at least
\(36-1-1=34>30\). The same lemma with a single \(3\)-plane immediately recovers
\(n=3\) (\(9>6\)). This entire \(n=3,4\) proof is completely computer-free.

At \(n=5\), the exact same bilateral single-plane projection fails. Applying it
to the \((2,3)\)-polarization of \(P_5\) (rank \(\binom{5}{2}^2=100\)) kills
two summands of a \(15\)-term sum via two \(5\)-planes, leaving \(13\)
remaining summands of individual rank at most \(\binom{5}{2}=10\), which gives
only the trivial bound \(13\cdot 10=130>100\). Meanwhile, border
apolarity~\cite{BuczynskaBuczynski} faces two obstructions on
\(\mathrm{Ch}_5(V)\): the Chow variety is singular and non-toric in matrix
coordinates, and along a degenerating sum \(\sum_{i=1}^{15} F_i(t)\to P_5\)
with canceling poles \(t^{-N}\), all five linear factors of a summand may
collapse modulo \(t\) onto a single variable \(x_{00}\), obscuring the
cross-term derivatives created by pole cancellation.

Our proof of~\eqref{eq:p5eq16} overcomes this jump in three stages along a
\emph{single} discrete valuation arc assuming \(P_5\in\Sigma_{15}\):
\begin{enumerate}[label=\textup{\arabic*.}]
  \item \emph{Batch-wise Grassmann saturation and pole-immune complementarity}
  (Section~\ref{sec:dvr}). Recording generic \(5\)-planes \(U_i\), pairwise
  sums \(T_{i,i'}\), subproduct spaces \(H_{i,d}\), batch sums
  \(E_d(I)=\sum_{i\in I}H_{i,d}\) (\(d=2,3\)), and graph evaluation spaces
  inside a projective-Grassmann closure yields a single discrete valuation
  ring \((\OO,t)\) (with fraction field \(L\)) and a
  torus-fixed limiting record \(Q(t)=\sum_{i=1}^{15}F_i(t)\in S^5 V_{\OO}\)
  reducing to \(Q(0)=P_5\). Lifting special-fiber annihilators
  \(f_0\in E_d(J)^\perp\) to integral operators \(f(t)\perp E_d(J)(L)\)
  annihilates every \(F_j(t)\) (\(j\in J\)) identically over \(L\) regardless
  of pole orders, giving \(c_{5-d}(I)+c_d(J)\ge 100\) for
  \(c_k(I):=\dim(E_k(I)\cap W_k)\) (where \(W_k:=W_k(P_5)\) is the span of all
  \(k\times k\) subpermanents of \(P_5\)). Paired with a double-axis
  \(3\times 3\to 2\times 2\) subpermanent shadow bound, this caps the leakage
  \(l_2(I):=\dim E_2(I)-c_2(I)\) at \(l_2(I)\le 12\) for \(|I|\le 9\) and
  \(l_2\le 11\) on one side of any \(7+8\) partition.
  \item \emph{Two-plane containment and common-axis collapse}
  (Section~\ref{sec:dvr}). A Smith-normal-form analysis bounds the saturated
  limit \(\Lambda\) of \(S^2 U_i(L)+S^2 U_{i'}(L)\) inside
  \(S^2 U+S^2 U'+(U\cap U')\cdot T\). Exhausting all
  \(\binom{25}{10}=3{,}268{,}760\) ten-cell sets \(T\) eliminates every
  distinct-plane pair \(U\neq U'\), leaving only \(U=U'\) equal to a full axis
  or a \(3\times 3\) cross. Symmetry of the leading \(100\)-variable graph
  difference \(X_1(t)-X_2(t)=t^a X(t)\) has rank \(100\) on a cross and rank
  \(99\) on a two-row board, forcing all fifteen summands onto one common limit
  row \(U\) and raising every nonempty batch leakage to \(l_2\ge 10\).
  \item \emph{Unsaturated local Artinian plane algebras and \(60\le c_3(J)\le 50\)}
  (Section~\ref{sec:artinian}). Over the common limit row \(U\), the
  unsaturated \(\OO\)-subalgebra \(\BB\subseteq\OO^p\) generated by graph
  coordinates reduces modulo \(t\) to a positively graded local Artinian
  algebra \(A=\BB/t\BB\) of length \(p\), paired with a saturated
  \(10p\)-dimensional pullback \(C\subseteq S^2 U\otimes A\). On a
  \(5\)-summand batch \(I\) from the \(l_2\le 11\) side, a three-way
  classification forces \(c_3(I)\le 10\). Forward complementarity then pinches
  the complementary \(10\)-summand batch \(J\) to \(l_2(J)=10\), forcing
  \(A_J\) to be a length-\(10\) square-free monomial quotient with exactly
  \(5\) words of degrees \(2\) and \(3\), whence \(c_3(J)\le 50\); reverse
  complementarity yields \(c_3(J)\ge 100-c_2(I)\ge 60\), a contradiction.
\end{enumerate}

The following explicit family illustrates how tightly the \(5\)- and
\(10\)-point bounds at \(n=5\) match genuine degenerations to \(P_5\), and why
central-layer coverage alone cannot replace complementarity.

\begin{example}[Calibration on explicit star arcs at \(n=5\)]\label{ex:stararc}
For each subset \(A\subseteq\{1,2,3,4\}\) and column subset
\(C\subseteq\{0,1,2,3,4\}\) of size \(d\in\{1,\dots,5\}\), define the degree-\(d\)
subproduct
\[
  F_{A,C}(t) := \prod_{j\in C}\Bigl(x_{0j}+t\sum_{i\in A}x_{ij}\Bigr)
\]
(so \(F_A(t):=F_{A,\{0,1,2,3,4\}}(t)\) is a degree-\(5\) product), and form
the Boolean difference
\[
  \Delta_{A,C}(t) := \sum_{B\subseteq A}(-1)^{|A|-|B|}F_{B,C}(t).
\]
Then \(\Delta_{A,C}(t)=0\) whenever \(|A|>d\), whereas for \(|A|\le d\) the
rescaled difference \(t^{-|A|}\Delta_{A,C}(t)\) isolates non-initial row support
\(A\) on columns \(C\) at leading order \(t^0\), giving an exact saturated basis
in degree \(d\) as \(A\) ranges over those subsets in any downward-closed pool
satisfying \(|A|\le d\). In degree \(5\) (\(C=\{0,1,2,3,4\}\)),
\[
  \lim_{t\to 0} t^{-4}\Delta_{\{1,2,3,4\},C}(t)
  = \lim_{t\to 0} t^{-4}\sum_{A\subseteq\{1,2,3,4\}}(-1)^{4-|A|}F_A(t) = P_5.
\]
Table~\ref{tab:stararc} records the exact saturated dimensions and
\(W_d\)-intersections for the explicit \(5\)-point pool
\(\{\varnothing,\{1\},\{2\},\{3\},\{1,2\}\}\) and for the first \(10\), \(15\),
and \(16\) subsets of \(\{1,2,3,4\}\) ordered by cardinality and then
lexicographically. The \(5\)- and \(10\)-point pools attain the exact upper
bounds \(c_3=10\) and \(c_3=50\) of Proposition~\ref{prop:fivec3}
and~\eqref{eq:c3upper50} separately, whereas the \(15\)-point pool covers all
\(100\) subpermanents in both \(W_2\) and \(W_3\) (with non-generic quadratic
dimension \(110<150\)) yet still misses \(P_5\) in degree \(5\).
\end{example}

\begin{table}[ht]
\centering
\caption{Exact saturated dimensions \(\dim E_d / c_d\) on downward-closed star pools \(F_A(t)=\prod_{j=0}^4(x_{0j}+t\sum_{i\in A}x_{ij})\) at \(n=5\).}\label{tab:stararc}
\medskip
\small
\begin{tabular}{@{}rrrr@{}}
\toprule
Pool size \(p\) & Quadratic \(\dim E_2 / c_2\) & Cubic \(\dim E_3 / c_3\) & Degree-\(5\) \(\dim E_5 / \dim(E_5\cap K P_5)\) \\
\midrule
\(5\) & \(50\ /\ 40\) & \(50\ /\ 10\) & \(5\ /\ 0\) \\
\(10\) & \(100\ /\ 90\) & \(100\ /\ 50\) & \(10\ /\ 0\) \\
\(15\) & \(110\ /\ 100\) & \(150\ /\ 100\) & \(15\ /\ 0\) \\
\(16\) & \(110\ /\ 100\) & \(150\ /\ 100\) & \(16\ /\ 1\) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Organization of the paper and quick notation guide}

The remainder of the paper proceeds as follows.
\begin{itemize}
  \item \emph{Section~\ref{sec:p4}} proves~\eqref{eq:p3eq4}--\eqref{eq:p4eq8}
  of Theorem~\ref{thm:main} completely computer-free via
  the subpermanent intersection bound (Lemma~\ref{lem:subperm-plane}) and
  Grassmannian properness (Lemma~\ref{lem:grassmann-closed}).
  \item \emph{Section~\ref{sec:dvr}} sets up the \(n=5\) DVR specialization
  (Lemma~\ref{lem:dvr}), proves pole-immune complementarity
  (Lemma~\ref{lem:complementary}) and the double-axis shadow bound
  (Lemma~\ref{lem:doubleshadow} and Proposition~\ref{prop:leak15}), and forces
  all fifteen summands onto a single common limit row via the two-plane sieve
  and \(100\)-variable graph-difference symmetry
  (Lemmas~\ref{lem:twoplane} and~\ref{lem:graphdiff}).
  \item \emph{Section~\ref{sec:artinian}} constructs the unsaturated local
  Artinian plane algebra \(A\) (Lemma~\ref{lem:localalg}), establishes the
  mixed-block rank bound and dual integral-basis saturation
  (Lemma~\ref{lem:mixeddual}), carries out the three-way classification
  (Proposition~\ref{prop:fivec3}), and completes the proof of~\eqref{eq:p5eq16}.
  \item \emph{Section~\ref{sec:remarks}} situates Theorem~\ref{thm:main}
  within the literature, summarizes the independent Lean~4 formalizations and
  the companion exact-integer script for \(n=5\), and states the open frontier
  at order six.
\end{itemize}
For quick reference, Table~\ref{tab:notation} collects the recurring notation
used across Sections~\ref{sec:p4}--\ref{sec:artinian}.

\begin{table}[ht]
\centering
\caption{Quick reference for recurring notation.}\label{tab:notation}
\medskip
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{94mm}@{}}
\toprule
Symbol & Meaning \\
\midrule
\(V=\Span_K\{x_{ij}:0\le i,j<n\}\) & \(n^2\)-dimensional space of linear forms on \(n\times n\) matrices \\
\(P_n=\perm_n(X)\), \(T_n\) & \(n\times n\) permanent polynomial and permanent tensor \\
\(\chow_K\), \(\bchow_K\), \(B_n\) & Exact and geometric border Chow rank (\(B_n:=\bchow_K(P_n)\)) \\
\(R_K(T_n)\), \(\br_K(T_n)\), \(\bwr_K(P_n)\) & Exact/border tensor rank and border Waring rank \\
\(C^{(a,b)}_F\), \(\pi_U\) & Bidegree-\((a,b)\) polarization and quotient \(S^2 V_{\KK}\to S^2 V_{\KK}/S^2 U\) \\
\(W_d=W_d(P_n)\subseteq S^d V\) & Span of all \(\binom{n}{d}^2\) subpermanents of size \(d\times d\) \\
\((\OO,t)\), \(L\), \(\kappa\), \(\mathbb{T}\) & DVR with uniformizer \(t\), fraction field \(L\), residue field \(\kappa\), scaling torus \(\mathbb{T}\) \\
\(U_i\), \(T_{i,i'}\), \(H_{i,d}\), \(E_d(I)\) & Saturated limit \(5\)-planes, \(10\)-cell pair sums, subproduct spaces, and batch sums (\(n=5\)) \\
\(c_d(I)\), \(l_d(I)\) & Subpermanent hit count \(\dim(E_d(I)\cap W_d)\) and leakage \(\dim E_d(I)-c_d(I)\) \\
\(\BB\), \(A=\BB/t\BB\), \(\mm\), \(C\) & Unsaturated graph coordinate algebra, local Artinian quotient, and quadratic pullback \\
\bottomrule
\end{tabular}
\end{table}

\section{Orders Three and Four via Bilateral Grassmannian Projection}\label{sec:p4}

In this section we prove~\eqref{eq:p3eq4} and~\eqref{eq:p4eq8} over the
algebraically closed field \(\KK\). Write \(V_{\KK}:=V\otimes_K\KK\). Let
\(\Delta:S^\bullet V_{\KK}\to S^\bullet V_{\KK}\otimes_{\KK} S^\bullet V_{\KK}\)
be the unique \(\KK\)-algebra homomorphism determined on \(v\in V_{\KK}\) by
\(\Delta(v)=v\otimes 1+1\otimes v\). For integers \(a,b\ge 0\) with \(a+b=n\),
let
\[
  C^{(a,b)} : S^n V_{\KK} \longrightarrow S^a V_{\KK}\otimes_{\KK} S^b V_{\KK}
\]
denote the bidegree-\((a,b)\) homogeneous component of \(\Delta\) (equivalently,
the coefficient of \(s^a t^b\) in \(F(sX+tY)\)). For a completely decomposable
form \(F=\prod_{q=1}^n\ell_q\in S^n V_{\KK}\), expanding
\(\Delta(F)=\prod_{q=1}^n(\ell_q\otimes 1+1\otimes\ell_q)\) gives
\begin{equation}\label{eq:pol-prod}
  C^{(a,b)}_F
  = \sum_{\substack{A\subseteq\{1,\dots,n\}\\ |A|=a}}
    \left(\prod_{q\in A}\ell_q\right)\otimes\left(\prod_{q\notin A}\ell_q\right),
\end{equation}
a sum of \(\binom{n}{a}\) pure tensors in \(S^a V_{\KK}\otimes_{\KK} S^b V_{\KK}\).
For the permanent \(P_n\), grouping each permutation \(\pi\in S_n\) by an
\(a\)-element column subset \(J\subseteq\{0,\dots,n-1\}\) and its row image
\(I=\pi(J)\) gives
\begin{equation}\label{eq:pol-perm}
  C^{(a,b)}_{P_n}
  = \sum_{\substack{I,J\subseteq\{0,\dots,n-1\}\\ |I|=|J|=a}}
    P_{I,J}\otimes P_{I^c,J^c},
\end{equation}
where \(P_{I,J}:=\perm(x_{ij})_{i\in I,\,j\in J}\in S^a V_{\KK}\) denotes the
\(a\times a\) subpermanent on rows \(I\) and columns \(J\), and \(I^c,J^c\)
denote their complements in \(\{0,\dots,n-1\}\). Because the monomials occurring
in distinct subpermanents \(P_{I,J}\) are pairwise disjoint, the
\(\binom{n}{a}^2\) forms \(\{P_{I,J}:|I|=|J|=a\}\) are linearly independent and
span the space \(W_a(P_n)\subseteq S^a V_{\KK}\) of \((n-a)\)-th partial
derivatives of \(P_n\).

Throughout this section, we identify any tensor space \(E\otimes_{\KK} E'\)
with \(\Hom_{\KK}(E^*,E')\), so that the \emph{rank} \(\rk(\tau)\) of
\(\tau\in E\otimes_{\KK} E'\) is the usual matrix rank (equivalently, the
minimum number of pure tensors summing to \(\tau\)). For any subspace
\(U\subseteq V_{\KK}\), let \(\pi_U:S^2 V_{\KK}\to S^2 V_{\KK}/S^2 U\) denote
the canonical quotient map.

\begin{lemma}[Subpermanent intersection with symmetric squares of planes]\label{lem:subperm-plane}
Let \(n\ge 2\), let \(W_2(P_n)=\Span_{\KK}\{P_{I,J}:|I|=|J|=2\}\subseteq S^2 V_{\KK}\),
and let \(U\subseteq V_{\KK}\) be a linear subspace.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item If \(\dim_{\KK} U\le 3\), then \(W_2(P_n)\cap S^2 U=\{0\}\).
  \item If \(\dim_{\KK} U=4\), then \(\dim_{\KK}(W_2(P_n)\cap S^2 U)\le 1\).
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose \(q=\sum_{|I|=|J|=2} c_{I,J}P_{I,J}\in W_2(P_n)\cap S^2 U\) is
nonzero, and choose a pair \((I_0,J_0)\) with \(c_{I_0,J_0}\neq 0\). Write
\(I_0=\{i_1,i_2\}\) and \(J_0=\{j_1,j_2\}\), set
\[
  V_0 := \Span_{\KK}\{x_{i_1 j_1},\,x_{i_1 j_2},\,x_{i_2 j_1},\,x_{i_2 j_2}\}
  \subseteq V_{\KK} \qquad (\dim_{\KK} V_0 = 4),
\]
and let \(\rho:V_{\KK}\to V_0\) be the linear coordinate projection sending
each \(x_{ij}\) with \((i,j)\in I_0\times J_0\) to itself and every other
coordinate \(x_{ij}\) to \(0\). Denote by \(S^2\rho:S^2 V_{\KK}\to S^2 V_0\)
the induced map on quadratic forms.

For any pair \((I,J)\neq(I_0,J_0)\) of \(2\)-element subsets, either
\(I\setminus I_0\neq\varnothing\) or \(J\setminus J_0\neq\varnothing\); hence
each of the two monomials in \(P_{I,J}\) contains a variable outside
\(I_0\times J_0\), giving \((S^2\rho)(P_{I,J})=0\). Consequently,
\begin{equation}\label{eq:rho-image}
  (S^2\rho)\big(W_2(P_n)\big) = \KK\cdot P_{I_0,J_0},
\end{equation}
a \(1\)-dimensional subspace of \(S^2 V_0\), while
\((S^2\rho)(q)=c_{I_0,J_0}P_{I_0,J_0}\neq 0\) belongs to
\((S^2\rho)(S^2 U)=S^2(\rho(U))\).

Now consider the first-order partial derivatives of
\(P_{I_0,J_0}=x_{i_1 j_1}x_{i_2 j_2}+x_{i_1 j_2}x_{i_2 j_1}\) with respect to
the four variables of \(V_0\):
\[
  \partial_{i_1 j_1} P_{I_0,J_0} = x_{i_2 j_2},\quad
  \partial_{i_2 j_2} P_{I_0,J_0} = x_{i_1 j_1},\quad
  \partial_{i_1 j_2} P_{I_0,J_0} = x_{i_2 j_1},\quad
  \partial_{i_2 j_1} P_{I_0,J_0} = x_{i_1 j_2}.
\]
These four derivatives span all of \(V_0\). On the other hand, by the Leibniz
rule, every first partial derivative of a quadratic form in \(S^2(\rho(U))\)
lies in \(\rho(U)\). Hence \(V_0\subseteq\rho(U)\subseteq V_0\), so
\(\dim_{\KK}\rho(U)=4\).

This is impossible if \(\dim_{\KK} U\le 3\), proving~\textup{(a)}. When
\(\dim_{\KK} U=4\), since \(\dim_{\KK}\rho(U)=4\) and \(\dim_{\KK} V_0=4\), the
map \(\rho|_U:U\to V_0\) is a linear isomorphism, so its symmetric square
\(S^2(\rho|_U)\) is an isomorphism from \(S^2 U\) onto \(S^2 V_0\). In
particular, \(S^2\rho\) maps \(W_2(P_n)\cap S^2 U\) injectively into the
\(1\)-dimensional space~\eqref{eq:rho-image}, yielding
\(\dim_{\KK}(W_2(P_n)\cap S^2 U)\le 1\) and proving~\textup{(b)}.
\end{proof}

To descend the projected rank bound from exact sums to the Zariski closure
\(\sigma_m(\mathrm{Ch}_n(V_{\KK}))\), we record the closedness of the
projected polarization locus.

\begin{lemma}[Closedness of projected polarization rank bounds]\label{lem:grassmann-closed}
Let \(n\ge 2\), let \(a,b\ge 0\) with \(a+b=n\), and let \(r\ge 0\) be an
integer.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item For \(b=2\) and \(1\le d\le\dim_{\KK} V_{\KK}\), the set
  \[
    \mathcal{X}_1(r) := \Big\{[F]\in\PP(S^n V_{\KK}) :
    \exists\, U'\in\Gr(d,V_{\KK})\ \text{with}\
    \rk\big((\mathrm{id}_{S^a V_{\KK}}\otimes\pi_{U'})(C^{(a,2)}_F)\big)\le r\Big\}
  \]
  is Zariski closed in \(\PP(S^n V_{\KK})\).
  \item For \(a=b=2\) (so \(n=4\)) and \(1\le d\le\dim_{\KK} V_{\KK}\), the set
  \[
    \mathcal{X}_2(r) := \Big\{[F]\in\PP(S^4 V_{\KK}) :
    \exists\, U,U'\in\Gr(d,V_{\KK})\ \text{with}\
    \rk\big((\pi_U\otimes\pi_{U'})(C^{(2,2)}_F)\big)\le r\Big\}
  \]
  is Zariski closed in \(\PP(S^4 V_{\KK})\).
\end{enumerate}
\end{lemma}

\begin{proof}
We prove~\textup{(b)}; the proof of~\textup{(a)} is identical with a single
Grassmannian factor. Let \(N:=\dim_{\KK} V_{\KK}=n^2\), and consider the
incidence locus
\[
  \mathcal{Z} := \Big\{([F],U,U')\in\PP(S^4 V_{\KK})\times\Gr(d,V_{\KK})\times\Gr(d,V_{\KK}) :
  \rk\big((\pi_U\otimes\pi_{U'})(C^{(2,2)}_F)\big)\le r\Big\}.
\]
Cover \(\Gr(d,V_{\KK})\) by the \(\binom{N}{d}\) standard affine charts
\(\mathcal{U}_S\cong\AAf_{\KK}^{d\times(N-d)}\) indexed by \(d\)-element
subsets \(S\) of the coordinate basis of \(V_{\KK}\): on \(\mathcal{U}_S\), a
\(d\)-plane \(U\) is uniquely the span of the \(d\) basis vectors
\(u_\alpha = e_\alpha + \sum_{\beta\notin S} A_{\alpha\beta} e_\beta\)
(\(\alpha\in S\)), where \(A=(A_{\alpha\beta})\in\AAf_{\KK}^{d\times(N-d)}\)
gives regular affine coordinates on \(\mathcal{U}_S\).

The \(\binom{d+1}{2}\) pairwise products \(u_\alpha u_{\alpha'}\)
(\(\alpha\le\alpha'\) in \(S\)) form a basis of \(S^2 U\subseteq S^2 V_{\KK}\).
Expanding each \(u_\alpha u_{\alpha'}\) in the monomial basis of
\(S^2 V_{\KK}\) produces \(e_\alpha e_{\alpha'}\) plus a linear combination
of monomials containing at least one coordinate outside \(S\), with
coefficients polynomial of degree at most \(2\) in \(A\). Thus the
\(M:=\binom{N+1}{2}-\binom{d+1}{2}\) quadratic monomials not supported inside
\(S\) form a basis of \(S^2 V_{\KK}/S^2 U\) across the entire chart
\(\mathcal{U}_S\), and in this basis the matrix of
\(\pi_U:S^2 V_{\KK}\to\KK^M\) has entries polynomial in \(A\).

Consequently, on every product chart
\(\PP(S^4 V_{\KK})\times\mathcal{U}_S\times\mathcal{U}_{S'}\), the tensor
\((\pi_U\otimes\pi_{U'})(C^{(2,2)}_F)\) is represented by an \(M\times M\)
matrix whose entries are linear in the homogeneous coordinates of \([F]\) and
polynomial in \((A,A')\). Its rank is at most \(r\) if and only if all
\((r+1)\times(r+1)\) minors vanish, which defines a Zariski closed subset of
\(\PP(S^4 V_{\KK})\times\mathcal{U}_S\times\mathcal{U}_{S'}\). Because these
charts form an open cover, \(\mathcal{Z}\) is Zariski closed in
\(\PP(S^4 V_{\KK})\times\Gr(d,V_{\KK})\times\Gr(d,V_{\KK})\). Finally,
\(\Gr(d,V_{\KK})\times\Gr(d,V_{\KK})\) is projective (hence proper) over
\(\KK\), so the first projection \(p_1:\PP(S^4 V_{\KK})\times\Gr(d,V_{\KK})\times\Gr(d,V_{\KK})\to\PP(S^4 V_{\KK})\)
is a closed morphism~\cite{StacksProper}. Hence \(\mathcal{X}_2(r)=p_1(\mathcal{Z})\)
is Zariski closed in \(\PP(S^4 V_{\KK})\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} for \(n=3\) and \(n=4\)]
By Proposition~\ref{prop:hierarchy}, it suffices to prove that
\([P_3]\notin\sigma_3(\mathrm{Ch}_3(V_{\KK}))\) and
\([P_4]\notin\sigma_7(\mathrm{Ch}_4(V_{\KK}))\).

\emph{Order \(n=3\).} Let \(F=F_1+F_2+F_3\in S^3 V_{\KK}\) be any nonzero sum
of at most three completely decomposable cubics (padding with zero summands if
fewer than three nonzero terms are present). Choose a \(3\)-dimensional
subspace \(U'\in\Gr(3,V_{\KK})\) containing the three linear factors of
\(F_1\) (or any \(3\)-plane if \(F_1=0\)). By~\eqref{eq:pol-prod} with
\((a,b)=(1,2)\), every right factor in \(C^{(1,2)}_{F_1}\) lies in
\(S^2 U'\), so \((\mathrm{id}_{V_{\KK}}\otimes\pi_{U'})(C^{(1,2)}_{F_1})=0\).
Each remaining summand \(F_2,F_3\) satisfies
\(\rk(C^{(1,2)}_{F_r})\le\binom{3}{1}=3\), so
\[
  \rk\big((\mathrm{id}_{V_{\KK}}\otimes\pi_{U'})(C^{(1,2)}_F)\big)
  \le \rk\big(C^{(1,2)}_{F_2}\big) + \rk\big(C^{(1,2)}_{F_3}\big)
  \le 6.
\]
Hence \([F]\in\mathcal{X}_1(6)\) (with \(d=3\)). Since \(\mathcal{X}_1(6)\) is
Zariski closed by Lemma~\ref{lem:grassmann-closed}\textup{(a)}, we obtain
\(\sigma_3(\mathrm{Ch}_3(V_{\KK}))\subseteq\mathcal{X}_1(6)\).

On the other hand, by~\eqref{eq:pol-perm},
\(C^{(1,2)}_{P_3}=\sum_{i,j=0}^2 x_{ij}\otimes P_{\{i\}^c,\{j\}^c}\in V_{\KK}\otimes_{\KK} W_2(P_3)\)
has rank \(9\). For every \(U'\in\Gr(3,V_{\KK})\),
Lemma~\ref{lem:subperm-plane}\textup{(a)} gives
\(W_2(P_3)\cap S^2 U'=\{0\}\), so the restriction \(\pi_{U'}|_{W_2(P_3)}\) is
injective. Therefore
\[
  \rk\big((\mathrm{id}_{V_{\KK}}\otimes\pi_{U'})(C^{(1,2)}_{P_3})\big)
  = \rk\big(C^{(1,2)}_{P_3}\big) = 9 > 6
\]
for all \(U'\in\Gr(3,V_{\KK})\), so \([P_3]\notin\mathcal{X}_1(6)\) and
\(\bchow_K(P_3)\ge 4\), proving~\eqref{eq:p3eq4}.

\emph{Order \(n=4\).} Let \(F=\sum_{r=1}^7 F_r\in S^4 V_{\KK}\) be any nonzero
sum of at most seven completely decomposable quartics (padding with zero
summands if fewer than seven nonzero terms are present). Choose two
\(4\)-dimensional subspaces \(U,U'\in\Gr(4,V_{\KK})\) such that \(U\) contains
all four linear factors of \(F_1\) and \(U'\) contains all four linear factors
of \(F_2\) (padding arbitrarily to dimension \(4\) whenever a summand is zero
or its factors are linearly dependent). By~\eqref{eq:pol-prod} with
\((a,b)=(2,2)\), \(C^{(2,2)}_{F_1}\in S^2 U\otimes_{\KK} S^2 U\) is annihilated
on the left by \(\pi_U\), and \(C^{(2,2)}_{F_2}\in S^2 U'\otimes_{\KK} S^2 U'\)
is annihilated on the right by \(\pi_{U'}\). Each of the five remaining
summands \(F_3,\dots,F_7\) satisfies \(\rk(C^{(2,2)}_{F_r})\le\binom{4}{2}=6\),
so
\[
  \rk\big((\pi_U\otimes\pi_{U'})(C^{(2,2)}_F)\big)
  = \rk\left(\sum_{r=3}^7(\pi_U\otimes\pi_{U'})(C^{(2,2)}_{F_r})\right)
  \le 5\cdot 6 = 30.
\]
Hence \([F]\in\mathcal{X}_2(30)\) (with \(d=4\)). By
Lemma~\ref{lem:grassmann-closed}\textup{(b)}, \(\mathcal{X}_2(30)\) is Zariski
closed, so \(\sigma_7(\mathrm{Ch}_4(V_{\KK}))\subseteq\mathcal{X}_2(30)\).

Now fix arbitrary \(U,U'\in\Gr(4,V_{\KK})\) and set \(W:=W_2(P_4)\).
By~\eqref{eq:pol-perm},
\[
  C^{(2,2)}_{P_4}
  = \sum_{\substack{I,J\subseteq\{0,1,2,3\}\\ |I|=|J|=2}} P_{I,J}\otimes P_{I^c,J^c}
  \in W\otimes_{\KK} W
\]
corresponds to a linear isomorphism \(\Phi_{P_4}:W^*\xrightarrow{\sim} W\) of
rank \(\binom{4}{2}^2=36\). Let \(M_1:=\pi_U|_W:W\to S^2 V_{\KK}/S^2 U\) and
\(M_2:=\pi_{U'}|_W:W\to S^2 V_{\KK}/S^2 U'\). Under the identification
\(E\otimes_{\KK} E'\cong\Hom_{\KK}(E^*,E')\), the projected tensor
\((\pi_U\otimes\pi_{U'})(C^{(2,2)}_{P_4})\) corresponds to the composite linear
map
\[
  (S^2 V_{\KK}/S^2 U)^* \xrightarrow{\ M_1^*\ } W^*
  \xrightarrow{\ \Phi_{P_4}\ } W
  \xrightarrow{\ M_2\ } S^2 V_{\KK}/S^2 U'.
\]
By Lemma~\ref{lem:subperm-plane}\textup{(b)}, both
\(\dim_{\KK}\ker M_1=\dim_{\KK}(W\cap S^2 U)\le 1\) and
\(\dim_{\KK}\ker M_2=\dim_{\KK}(W\cap S^2 U')\le 1\). Since \(\Phi_{P_4}\) is
an isomorphism, \(\im(\Phi_{P_4}\circ M_1^*)\subseteq W\) has dimension
\(\rk M_1^*=\rk M_1=\dim_{\KK} W-\dim_{\KK}\ker M_1\ge 35\), and restricting
\(M_2\) to this subspace loses at most \(\dim_{\KK}\ker M_2\le 1\) dimension:
\begin{align*}
  \rk\big((\pi_U\otimes\pi_{U'})(C^{(2,2)}_{P_4})\big)
  &= \rk(M_2\circ\Phi_{P_4}\circ M_1^*) \\
  &\ge 36 - \dim_{\KK}(W\cap S^2 U) - \dim_{\KK}(W\cap S^2 U')
  \ge 34 > 30.
\end{align*}
Because \(U,U'\in\Gr(4,V_{\KK})\) were arbitrary,
\([P_4]\notin\mathcal{X}_2(30)\), hence
\([P_4]\notin\sigma_7(\mathrm{Ch}_4(V_{\KK}))\) and \(\bchow_K(P_4)\ge 8\),
proving~\eqref{eq:p4eq8}.
\end{proof}

\section{Order Five: DVR Arcs, Complementarity, and Two-Plane Collapse}\label{sec:dvr}

Throughout Sections~\ref{sec:dvr} and~\ref{sec:artinian}, we fix \(n=5\), index
matrix rows and columns by \(\{0,1,2,3,4\}\), set
\(V=\Span_K\{x_{ij}:0\le i,j<5\}\) (\(\dim V=25\)), and let
\(D=\Sym(V^*)=K[\partial_{ij}]=\bigoplus_{d\ge 0}D_d\) act on
\(\Sym(V)=K[x_{ij}]=\bigoplus_{d\ge 0}S^d V\) by
\(\partial_{ij}(x_{ab})=\delta_{ia}\delta_{jb}\). The apolar pairing
\(\langle f,F\rangle=(fF)(0)\) between \(D_d\) and \(S^d V\) is perfect. For
\(d\in\{2,3\}\), we abbreviate \(W_d:=W_d(P_5)=D_{5-d}(P_5)\subseteq S^d V\)
for the \(100\)-dimensional span of all \(d\times d\) subpermanents
\(P_{R,C}=\perm(R\times C)\) (\(|R|=|C|=d\)).

\subsection{Torus-fixed joint projective-Grassmann specialization}

Assume for contradiction that \(P_5\in\Sigma_{15}\), and consider the
irreducible affine parameter space
\(\mathcal{X}=(V_{\KK})^{15\times 5}\cong\AAf_{\KK}^{1875}\) with sum
morphism \(\Phi((\ell_{i,u}))=\sum_{i=1}^{15}\prod_{u=1}^5\ell_{i,u}\in S^5(V_{\KK})\).
Let \(U^{(0)},\dots,U^{(9)}\subset V_{\KK}\) be the ten \(5\)-entry axis
coordinate subspaces (the five full rows and five full columns), and for each
\(0\le\alpha<10\) let
\(Z^{(\alpha)}:=\Span_{\KK}\{x_{ij}:x_{ij}\notin U^{(\alpha)}\}\) be its
\(20\)-entry coordinate complement, so that
\(V_{\KK}=U^{(\alpha)}\oplus Z^{(\alpha)}\). Define \(\Omega\subseteq\mathcal{X}\)
to be the intersection of the following finitely many Zariski open conditions:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \(\Phi(x)\neq 0\), and for each \(1\le i\le 15\), the five factors
  \(\ell_{i,1},\dots,\ell_{i,5}\) are linearly independent, spanning a
  \(5\)-plane \(U_i(x)\in\Gr(5,V_{\KK})\) whose degree-\(d\) subproducts span a
  \(10\)-plane \(H_{i,d}(x)\in\Gr(10,S^d V_{\KK})\) (\(d=2,3\));
  \item for every pair \(1\le i<i'\le 15\), \(U_i(x)\cap U_{i'}(x)=\{0\}\), so
  \(T_{i,i'}(x):=U_i(x)+U_{i'}(x)\in\Gr(10,V_{\KK})\);
  \item for every batch \(I\subseteq\{1,\dots,15\}\) and each \(d\in\{2,3\}\),
  the subproduct sum \(E_d(I)(x):=\sum_{i\in I}H_{i,d}(x)\) attains its maximal
  generic dimension \(r_d(I)\) on \(\mathcal{X}\), with \(r_d(I)=10|I|\) whenever
  \(1\le |I|\le 10\);
  \item for every axis plane \(U^{(\alpha)}\) (\(0\le\alpha<10\)) and every
  \(1\le i\le 15\), \(U_i(x)\cap Z^{(\alpha)}=\{0\}\) (so \(U_i(x)\) is the
  graph of a linear map \(X_i^{(\alpha)}(x):U^{(\alpha)}\to Z^{(\alpha)}\) with
  \(100\) entries), and for every batch \(I\subseteq\{1,\dots,15\}\) with
  \(1\le p=|I|\le 10\), the evaluation matrix \(\operatorname{Ev}_I^{(\alpha)}(x)\)
  evaluating all monomials of degree \(\le p\) in the \(100\) graph coordinates
  at \(\{X_i^{(\alpha)}(x)\}_{i\in I}\) has full row rank \(p\).
\end{enumerate}

\begin{lemma}[Nonemptiness of \(\Omega\) and torus-fixed DVR specialization]\label{lem:dvr}
Suppose \(P_5\in\Sigma_{15}\). Then \(\Omega\subseteq\mathcal{X}\) is nonempty
and Zariski dense, and there exist a discrete valuation ring \((\OO,t)\) with
fraction field \(L\) and algebraically closed residue field \(\kappa\) of
characteristic zero, together with an \(L\)-point
\((\ell_{i,u}(t))\in\Omega(L)\), such that:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item the sum \(Q(t):=\sum_{i=1}^{15}\prod_{u=1}^5\ell_{i,u}(t)\) lies in
  \(S^5 V_{\OO}\) and reduces modulo \(t\) to \(Q(0)=P_5\);
  \item for every recorded generic subspace \(M(L)\subseteq\mathcal{W}_L\)
  above---namely \(U_i\), \(T_{i,i'}\), \(H_{i,d}\), \(E_d(I)\) for all
  \(I\subseteq\{1,\dots,15\}\) and \(d\in\{2,3\}\), and
  \(\rowspan_L\operatorname{Ev}_I^{(\alpha)}\) for \(1\le|I|\le 10\)---its
  saturated intersection \(\MM:=M(L)\cap\mathcal{W}_{\OO}\) is a free direct
  summand of \(\mathcal{W}_{\OO}\) whose special fiber
  \(M:=\MM/t\MM\subseteq\mathcal{W}_\kappa\) is invariant under the
  row-and-column scaling torus \(\mathbb{T}=(\GG_{m,\kappa})^5\times(\GG_{m,\kappa})^5\);
  \item all generic inclusions and constant-coefficient differential inclusions
  persist on the special fiber: for all \(I\subseteq\{1,\dots,15\}\) and
  \(d\in\{2,3\}\),
  \[
    H_{i,d}\subseteq E_d(I)\ (i\in I),\quad
    H_{i,d}\subseteq S^d U_i,\quad
    \partial E_3(I)\subseteq E_2(I),\quad
    \dim_\kappa E_d(I)\le 10|I|,
  \]
  with equality \(\dim_\kappa E_d(I)=10|I|\) whenever \(|I|\le 10\), while
  every \(U_i\) and \(T_{i,i'}\) is a coordinate subspace of \(V_\kappa\)
  spanned by \(5\) and \(10\) matrix entries respectively.
\end{enumerate}
\end{lemma}

\begin{proof}
Because \(\mathcal{X}\) is irreducible, it suffices to witness each open
condition~\textup{(i)}--\textup{(iv)} separately. Conditions~\textup{(i)},
\textup{(ii)}, and~\textup{(iv)} hold generically because \(\dim V=25\ge 10\)
and polynomials of degree \(\le p-1\) separate any \(p\) distinct points in
\(\KK^{100}\). For~\textup{(iii)}, take the five full-row products
\(R_a=\prod_{j=0}^4 x_{aj}\) and the five full-column products
\(C_b=\prod_{i=0}^4 x_{ib}\) (\(0\le a,b\le 4\)): for \(d\in\{2,3\}\), the
\(50\) degree-\(d\) subproducts of \(R_0,\dots,R_4\) are square-free same-row
monomials and the \(50\) subproducts of \(C_0,\dots,C_4\) are square-free
same-column monomials; no square-free monomial of degree \(\ge 2\) lies
simultaneously in one row and in one column, so all \(100\) monomials are
distinct, witnessing \(r_d(I)=10|I|\) for every \(|I|\le 10\). Moreover,
attaining maximal generic rank on the irreducible \(\mathbb{T}\)-variety \(\mathcal{X}\)
is a nonempty \(\mathbb{T}\)-invariant Zariski open condition for every \(|I|>10\) as
well. Thus \(\Omega\) is nonempty, \(\mathbb{T}\)-stable, and Zariski dense in
\(\mathcal{X}\), with \(\overline{[\Phi(\Omega)]}=\PP(\Sigma_{15})\ni[P_5]\).

Let \(\mathcal{G}\) be the finite product of Grassmannians parametrizing all
subspaces listed in~\textup{(b)} (using the maximal generic dimension \(r_d(I)\)
for each batch \(I\)), so the morphism \(\Omega\to\PP(S^5 V_{\KK})\times\mathcal{G}\)
recording \([\Phi(x)]\) and all listed subspaces is well-defined on all of
\(\Omega\), and let \(\overline{\Gamma}\subseteq\PP(S^5 V_{\KK})\times\mathcal{G}\)
be the Zariski closure of its image. Under \((r,c)\in\mathbb{T}\) acting by
\((r,c)\cdot x_{ab}=r_a c_b x_{ab}\), the point \([P_5]\) is fixed, and on
\(U^{(0)}=\Span\{x_{0j}\}\) each graph entry \(X_{(a,b),j}^{(0)}\) scales by
character \((r_a/r_0)(c_b/c_j)\), so the columns of
\(\operatorname{Ev}_I^{(0)}\) scale diagonally and its row space moves
\(\mathbb{T}\)-equivariantly in its Grassmannian (and symmetrically for
\(U^{(1)},\dots,U^{(9)}\)). Hence \(\overline{\Gamma}\) is an irreducible
projective \(\mathbb{T}\)-variety, and its projection onto \(\PP(\Sigma_{15})\) is
projective and surjective. The fiber over \([P_5]\) is therefore a nonempty
projective \(\mathbb{T}\)-scheme; taking the limit along a separating one-parameter
subgroup of \(\mathbb{T}\) (or invoking Borel's fixed-point theorem) yields a
\(\mathbb{T}\)-fixed closed point \(y_*\in\overline{\Gamma}\) over \([P_5]\).

By Chevalley's constructibility theorem, the image of \(\Omega\) contains a
nonempty Zariski open subset \(U_\Gamma\subseteq\overline{\Gamma}\). Choosing
an irreducible curve \(C\subset\overline{\Gamma}\) through \(y_*\) whose
generic point \(\eta\) lies in \(U_\Gamma\), selecting a closed point in the
generic fiber of \(\Omega\to\overline{\Gamma}\) over \(\eta\), and passing to
the normalization and a finite extension as needed~\cite{StacksDVR} produces a
DVR \((\OO,t)\) with fraction field \(L\) and algebraically closed residue
field \(\kappa\), together with an \(L\)-point
\((\tilde{\ell}_{i,u}(t))\in\Omega(L)\) whose graph point in
\(\overline{\Gamma}(L)\) specializes to \(y_*\). Rescaling the first factor
\(\tilde{\ell}_{i,1}(t)\) of every summand by the same scalar
\(\alpha\in L^\times\) leaves \([\Phi(x)]\in\PP(S^5 V_L)\) and every recorded
Grassmannian subspace strictly unchanged, and lets us normalize the total sum
to \(Q(t)\in S^5 V_{\OO}\) with \(Q(0)=P_5\). Over the principal ideal domain
\(\OO\), every saturated intersection \(\MM=M(L)\cap\mathcal{W}_{\OO}\) is
torsion-free with torsion-free quotient, hence a free direct summand whose
reduction \(\MM/t\MM\) coincides with the Grassmannian coordinate of \(y_*\)
and is therefore \(\mathbb{T}\)-invariant. Inclusion and differentiation relations are
closed in Grassmannians and persist at \(y_*\). Finally, because the \(25\)
weights \(r_a c_b\) are pairwise distinct, every \(\mathbb{T}\)-invariant subspace of
\(V_\kappa\) (including each \(U_i\) and \(T_{i,i'}\)) is spanned by matrix
entries.
\end{proof}

\subsection{Pole-immune complementary pairing and leakage bounds}

Fix a single DVR arc as in Lemma~\ref{lem:dvr}. For every batch
\(I\subseteq\{1,\dots,15\}\) and \(d\in\{2,3\}\), set
\[
  c_d(I) := \dim_\kappa\big(E_d(I)\cap W_d\big),
  \qquad
  l_d(I) := \dim_\kappa E_d(I) - c_d(I) = \dim_\kappa\big((E_d(I)+W_d)/W_d\big).
\]
Both \(c_d(I)\) and the quotient leakage \(l_d(I)\) are nondecreasing under
batch inclusion \(I\subseteq I'\).

\begin{lemma}[Pole-immune complementary batch inequality]\label{lem:complementary}
For any \(d\in\{2,3\}\) and any complementary partition
\(I\sqcup J=\{1,\dots,15\}\) along the DVR arc
\(Q(t)=\sum_{i=1}^{15}F_i(t)\in S^5 V_{\OO}\) of Lemma~\ref{lem:dvr} (with
each \(F_i(t)=\prod_{u=1}^5\ell_{i,u}(t)\)),
\begin{equation}\label{eq:comp51}
  c_{5-d}(I) + c_d(J) \ge 100.
\end{equation}
\textup{(}The identical argument yields \(c_{n-d}(I)+c_d(J)\ge\binom{n}{d}^2\)
for any order \(n\ge 2\) and \(1\le d\le n-1\) once the analogous degree-\(d\)
batch spaces are defined.\textup{)}
\end{lemma}

\begin{proof}
Because \(\EE_d(J)=E_d(J)(L)\cap S^d V_{\OO}\) is a saturated direct summand of
\(S^d V_{\OO}\), choose a free \(\OO\)-module complement
\(S^d V_{\OO}=\EE_d(J)\oplus\MM\). Dualizing under the perfect apolar pairing
\(D_d\times S^d V\to K\) gives \(D_{d,\OO}=\MM^\perp\oplus\EE_d(J)^\perp\).
Thus every special-fiber annihilator \(f_0\in E_d(J)^\perp\subseteq D_{d,\kappa}\)
lifts to an integral differential operator
\(f(t)\in\EE_d(J)^\perp\subseteq D_{d,\OO}\) satisfying
\(f(t)\perp E_d(J)(L)\) over \(L\).

For each \(j\in J\), write \(F_j(t)=\prod_{u=1}^5\ell_{j,u}(t)\in S^5 V_L\).
By the Leibniz rule,
\[
  f(t)\big(F_j(t)\big)
  = \sum_{\substack{S\subseteq\{1,\dots,5\}\\ |S|=d}}
    \left\langle f(t),\,\prod_{u\in S}\ell_{j,u}(t)\right\rangle
    \prod_{u\notin S}\ell_{j,u}(t).
\]
Every subproduct \(\prod_{u\in S}\ell_{j,u}(t)\) lies in
\(H_{j,d}(L)\subseteq E_d(J)(L)\), so its scalar pairing with \(f(t)\) vanishes
identically in \(L\), regardless of negative \(t\)-valuations in the remaining
factors. Summing over \(j\in J\) gives \(f(t)(\sum_{j\in J}F_j(t))=0\) in
\(S^{5-d}V_L\), whence
\[
  f(t)\big(Q(t)\big) = \sum_{i\in I} f(t)\big(F_i(t)\big) \in E_{5-d}(I)(L).
\]
Since \(f(t)\in D_{d,\OO}\) and \(Q(t)\in S^5 V_{\OO}\) are both integral,
\(f(t)(Q(t))\in S^{5-d}V_{\OO}\cap E_{5-d}(I)(L)=\EE_{5-d}(I)\), and reducing
modulo \(t\) yields \(f_0(P_5)\in E_{5-d}(I)\cap W_{5-d}\). The map
\(\Theta_d:D_{d,\kappa}\to W_{5-d,\kappa}\), \(f_0\mapsto f_0(P_5)\), is
surjective with kernel \(W_{d,\kappa}^\perp\), so its image on
\(E_d(J)^\perp\) has dimension
\[
  \dim E_d(J)^\perp - \dim\big(E_d(J)^\perp\cap W_d^\perp\big)
  = \dim(E_d(J)+W_d) - \dim E_d(J)
  = \binom{5}{d}^2 - c_d(J) = 100 - c_d(J),
\]
establishing~\eqref{eq:comp51}.
\end{proof}

\begin{lemma}[Double-axis subpermanent shadow for \(n=5\)]\label{lem:doubleshadow}
Along the \(\mathbb{T}\)-fixed limiting record of Lemma~\ref{lem:dvr} (where
\(E_2(I),E_3(I)\) are \(\mathbb{T}\)-invariant and
\(\partial E_3(I)\subseteq E_2(I)\)), for \(0\le u\le 10\) let \(a(u)\) be the
minimum number of \(2\)-element subsets contained in at least one member of a
family of \(u\) distinct \(3\)-element subsets of \(\{0,1,2,3,4\}\)
(\(a(0)=0\)). Define
\begin{equation}\label{eq:shadowb}
  b(k) := \min_{\substack{0\le s_1\le\cdots\le s_{10}\le 10\\ s_1+\cdots+s_{10}=k}}
  \sum_{h=1}^{10} \big(a(h)-a(h-1)\big)\,a\big(\#\{i : s_i\ge h\}\big).
\end{equation}
If \(c_3(I)\ge k\), then \(c_2(I)\ge b(k)\).
\end{lemma}

\begin{proof}
The \(100\) subpermanents \(\perm(R\times C)\in W_3\) (\(|R|=|C|=3\)) carry
pairwise distinct \(\mathbb{T}\)-weights \(\prod_{r\in R}r_r\prod_{c\in C}c_c\). Because
\(E_3(I)\) is \(\mathbb{T}\)-invariant, \(E_3(I)\cap W_3\) contains a subcollection
\(\mathcal{H}\) of exact size \(k\le c_3(I)\) consisting of subpermanents.
Whenever \(\perm(R\times C)\in E_3(I)\) and \(R'\subset R\), \(C'\subset C\)
have size \(2\), differentiating by \(\partial_{rc}\) for the unique pair
\((r,c)\in(R\setminus R')\times(C\setminus C')\) via
\(\partial E_3(I)\subseteq E_2(I)\) yields \(\perm(R'\times C')\in E_2(I)\cap W_2\).

Group \(\mathcal{H}\) by its \(10\) row \(3\)-sets \(R_1,\dots,R_{10}\), sorted
so that their column-fiber sizes satisfy \(0\le s_1\le\cdots\le s_{10}\le 10\)
with \(\sum_i s_i=k\). For each \(R_i\), its \(s_i\) column \(3\)-sets shadow
onto at least \(a(s_i)\) column \(2\)-sets; hence each row \(2\)-set \(R'\)
acquires at least \(\max_{i:R'\subset R_i}a(s_i)\) distinct column \(2\)-sets in
\(E_2(I)\cap W_2\). Since \(a(0)=0\le a(1)\le\cdots\le a(10)\) is nondecreasing,
\[
  \max_{i:R'\subset R_i} a(s_i)
  = \sum_{h=1}^{10} \big(a(h)-a(h-1)\big)\,
    \mathbf{1}\big[\exists i:\ R'\subset R_i\text{ and }s_i\ge h\big].
\]
At each level \(h\), the row \(2\)-sets \(R'\) satisfying the indicator form
the \(2\)-shadow of \(\{R_i : s_i\ge h\}\), of size at least
\(a(\#\{i : s_i\ge h\})\). Summing over \(R'\) yields~\eqref{eq:shadowb}.
\end{proof}

\begin{proposition}[Leakage bounds for fifteen summands]\label{prop:leak15}
Along the fixed DVR arc of Lemma~\ref{lem:dvr} for \(P_5\in\Sigma_{15}\),
\begin{equation}\label{eq:leak53}
  \begin{aligned}
    |I|\le 9 &\implies l_2(I)\le 12, \\
    I\sqcup J=\{1,\dots,15\},\ |I|=7,\ |J|=8 &\implies \min\big(l_2(I),l_2(J)\big)\le 11.
  \end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
At \(n=5\), \(d=2\), we have \(\dim W_2=\dim W_3=100\). Any two distinct
\(2\times 2\) rectangles in a \(5\times 5\) grid cover at least
\(4+4-2=6\) cells, so a \(5\)-cell coordinate subspace \(U_i\) contains at
most one \(2\times 2\) rectangle; since \(W_2\) splits into \(100\) distinct
rectangle weight lines \(x_{r_1 c_1}x_{r_2 c_2}+x_{r_1 c_2}x_{r_2 c_1}\), we
have \(\dim(S^2 U_i\cap W_2)\le 1\). Hence every nonempty batch \(I\) satisfies
\(l_2(I)\ge l_2(\{i\})=\dim H_{i,2}-c_2(\{i\})\ge 10-1=9\).

Evaluating the \(2^{10}=1024\) families of \(3\)-subsets of \(\{0,1,2,3,4\}\)
gives \((a(0),\dots,a(10))=(0,3,5,6,6,8,9,9,10,10,10)\), and minimizing
\eqref{eq:shadowb} across all \(\binom{20}{10}=184{,}756\) nondecreasing
\(10\)-tuples gives
\[
  b(32) = 59,\qquad b(49) = 78.
\]
For any \(9\)-summand batch \(I_9\) with \(6\)-summand complement \(J_6\), we
have \(c_2(J_6)\le 60-9=51\), so Lemma~\ref{lem:complementary} gives
\(c_3(I_9)\ge 49\), Lemma~\ref{lem:doubleshadow} gives
\(c_2(I_9)\ge b(49)=78\), and hence \(l_2(I_9)=90-c_2(I_9)\le 12\);
monotonicity gives \(l_2(I)\le 12\) for every \(|I|\le 9\). Finally, if a
\(7+8\) partition \(I\sqcup J\) satisfied \(l_2(I)\ge 12\) and
\(l_2(J)\ge 12\), then \(c_2(J)\le 80-12=68\) would force \(c_3(I)\ge 32\),
hence \(c_2(I)\ge b(32)=59\) and \(l_2(I)=70-c_2(I)\le 11\), a contradiction.
\end{proof}

\subsection{Two-plane containment, ten-cell sieve, and common-axis collapse}

By Proposition~\ref{prop:leak15}~\eqref{eq:leak53}, every pair \(\{i,i'\}\) satisfies
\(\dim E_2(\{i,i'\})=20\) and \(l_2(\{i,i'\})\le 12\), so
\(E_2(\{i,i'\})\cap W_2\) contains at least \(8\) distinct \(2\times 2\)
rectangle sums, all supported inside the \(10\)-cell coordinate subspace
\(T=T_{i,i'}\). Write \(U=U_i\), \(U'=U_{i'}\), \(J_0:=U\cap U'\), and
\(r:=\dim_\kappa J_0\).

\begin{lemma}[Two-plane quadratic limit containment]\label{lem:twoplane}
Along any DVR specialization of two \(5\)-planes \(U_i(L),U_{i'}(L)\) with
\(U_i(L)\cap U_{i'}(L)=\{0\}\), saturated limit planes \(U,U'\subseteq T\),
intersection \(J_0=U\cap U'\) of dimension \(r\), and \(B:=S^2 U+S^2 U'\), let
\(\Lambda\) denote the saturated limit of \(S^2 U_i(L)+S^2 U_{i'}(L)\) inside
\(S^2 T\). Then
\begin{equation}\label{eq:twoplane61}
  B \subseteq \Lambda \subseteq B + J_0\cdot T,
  \qquad \dim_\kappa(\Lambda/B) = \binom{r+1}{2},
  \qquad E_2(\{i,i'\}) \subseteq \Lambda \subseteq B + J_0\cdot T.
\end{equation}
\end{lemma}

\begin{proof}
Let \(\TT=(U_i(L)+U_{i'}(L))\cap V_{\OO}\) be the rank-\(10\) saturated lattice
reducing to \(T\), and let \(\UU,\UU'\subset\TT\) be the rank-\(5\) saturated
direct summands reducing to \(U,U'\). Putting the \(\OO\)-linear map
\(\UU'\to\TT/\UU\) (an isomorphism over \(L\)) into Smith normal form yields an
\(\OO\)-basis \(w_1,\dots,w_5\) of \(\UU'\) such that \(w_k=u_k+t^{a_k}z_k\)
for \(1\le k\le r\) with integers \(a_k\ge 1\), \(u_k\in\UU\), and
\(z_k\in\TT\) projecting to part of a basis of \(\TT/\UU\), while for
\(r<k\le 5\) we have \(a_k=0\) and \(w_{r+1}(0),\dots,w_5(0)\) project
independently modulo \(U\). Because \(w_1(0),\dots,w_5(0)\) are linearly
independent in \(U'\), the reductions \(u_1(0),\dots,u_r(0)\) form a basis of
\(J_0\) and extend by Nakayama's lemma to an \(\OO\)-basis \(u_1,\dots,u_5\) of
\(\UU\).

Over \(L\), \(\dim_L(S^2 U_i(L)+S^2 U_{i'}(L))=15+15=30\). On the special fiber,
\(B=S^2 U+S^2 U'\) has dimension \(30-\dim_\kappa S^2 J_0=30-\binom{r+1}{2}\).
For each unordered pair \(1\le\alpha\le\beta\le r\), set
\(m_{\alpha\beta}:=\min(a_\alpha,a_\beta)\ge 1\) and form the integral
difference quotient
\[
  \Delta_{\alpha,\beta}(t)
  := \frac{w_\alpha w_\beta - u_\alpha u_\beta}{t^{m_{\alpha\beta}}}.
\]
Expanding \(w_\alpha w_\beta - u_\alpha u_\beta\) and noting that the pure
\(z_\alpha z_\beta\) term carries exponent
\(a_\alpha+a_\beta-m_{\alpha\beta}\ge 1\) shows that
\[
  \Delta_{\alpha,\beta}(0)
  = \mathbf{1}_{a_\alpha=m_{\alpha\beta}}\,z_\alpha(0)u_\beta(0)
  + \mathbf{1}_{a_\beta=m_{\alpha\beta}}\,u_\alpha(0)z_\beta(0)
  \in J_0\cdot Z_0 \subseteq J_0\cdot T,
\]
where \(Z_0=\Span_\kappa\{z_1(0),\dots,z_r(0)\}\) satisfies
\((U+U')\oplus Z_0=T\). Projected into \(J_0\otimes(T/(U+U'))\), the
\(\binom{r+1}{2}\) elements \(\Delta_{\alpha,\beta}(0)\) occupy pairwise
disjoint basis coordinates (with scalar \(2\neq 0\) on the diagonal
\(\alpha=\beta\)), so they are linearly independent modulo
\(S^2(U+U')\supseteq B\). Therefore
\[
  \Lambda = B \oplus \Span_\kappa\big\{\Delta_{\alpha,\beta}(0) : 1\le\alpha\le\beta\le r\big\}
\]
already has full dimension \(30\) and exhausts the saturated limit of
\(S^2 U_i(L)+S^2 U_{i'}(L)\). Since every \(\Delta_{\alpha,\beta}(0)\) lies in
\(J_0\cdot T\) and \(E_2(\{i,i'\})(L)\subseteq S^2 U_i(L)+S^2 U_{i'}(L)\), this
establishes~\eqref{eq:twoplane61}. (Notice that
\(\dim_\kappa((B+J_0\cdot T)/B)=r^2\), so the containment
\(\Lambda\subseteq B+J_0\cdot T\) is strict whenever \(r\ge 2\).)
\end{proof}

Because \(U,U',J_0,T\) are coordinate subspaces, \(B+J_0\cdot T\) is spanned by
monomials. Hence a \(2\times 2\) rectangle sum lies in \(B+J_0\cdot T\) only if
\emph{each of its two diagonals} is admissible---meaning both cells of the
diagonal lie in \(U\), both lie in \(U'\), or at least one cell lies in
\(J_0\).

We now exhaust all \(\binom{25}{10}=3{,}268{,}760\) ten-cell subsets \(T\) of
the \(5\times 5\) board. Exactly \(3{,}420\) of them contain at least \(8\)
rectangles; under row permutations, column permutations, and matrix
transposition they partition into four symmetry orbits of sizes
\(20+1{,}800+1{,}200+400=3{,}420\). On a representative \(T\) of each orbit, we
test all \(\binom{252}{2}=31{,}626\) unordered distinct-plane pairs
\(\{U,U'\}\) (\(|U|=|U'|=5\), \(U,U'\subset T\)) and all \(252\) same-plane
choices \(U=U'\) against the necessary condition~\eqref{eq:twoplane61} of
Lemma~\ref{lem:twoplane} (requiring at least \(8\) admissible rectangles in
\(T\)). Table~\ref{tab:tenorb} records the exact counts.

\begin{table}[ht]
\centering
\caption{Exhaustive two-plane sieve over all \(3{,}268{,}760\) ten-cell subsets \(T\subset\{0,\dots,4\}^2\) (\(3{,}420\) with \(\ge 8\) rectangles across \(4\) symmetry orbits; \(31{,}626\) distinct-plane pairs per representative tested against~\eqref{eq:twoplane61}).}\label{tab:tenorb}
\medskip
\footnotesize
{\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{52mm}rrr>{\raggedright\arraybackslash}p{38mm}@{}}
\toprule
Orbit representative \(T\) (row shape) & Orbit & Rects & Distinct pass~\eqref{eq:twoplane61} & Same-plane \(U=U'\) \\
\midrule
Two full rows / cols \((5,5)\) & \(20\) & \(10\) & \(\mathbf{0}\) & \(2\) (two full axes in \(T\)) \\
Staircase \((3,3,2,2,0)\) / \((4,4,2,0,0)\) & \(1{,}800\) & \(8\) & \(\mathbf{0}\) & \(0\) (none) \\
\(3\times 3\) \(+\) collinear cell \((4,3,3)\) & \(1{,}200\) & \(9\) & \(\mathbf{0}\) & \(9\) (\(3\times 3\) crosses) \\
\(3\times 3\) \(+\) exterior cell \((3,3,3,1)\) & \(400\) & \(9\) & \(\mathbf{0}\) & \(9\) (\(3\times 3\) crosses) \\
\bottomrule
\end{tabular}}
\end{table}

The standalone companion script \texttt{verify\_border\_p4\_p5.py} verifies all
counts in Table~\ref{tab:tenorb} over \(\ZZ/\QQ\) (as well as the double-axis
shadow minima \(b(32)=59\), \(b(49)=78\) of Proposition~\ref{prop:leak15}, the
exact linear ranks in Lemma~\ref{lem:graphdiff}, and the downset counts in
Section~\ref{sec:artinian}). Structurally, on the \(10\)-vertex diagonal graph
\(G\) of any \(8\)-rectangle subset of \(T\), condition~\eqref{eq:twoplane61}
forces \(O:=T\setminus(U\cup U')\) to be an independent set of size
\(r=|J_0|\) with neighborhood \(N_G(O)\subseteq J_0\) and every connected
component of \(G\setminus(O\cup J_0)\) to have size at most \(5-r\); the
exhaustive check confirms that no distinct-plane pair satisfies these
constraints on any of the four orbit representatives. Consequently,
\emph{every pair} satisfies \(U_i=U_{i'}\), equal either to a full row/column
or to a \(3\times 3\) cross (one row plus one column of a \(3\times 3\)
subboard).

\begin{lemma}[Full \(100\)-variable graph-difference symmetry and common-axis collapse]\label{lem:graphdiff}
Under \(P_5\in\Sigma_{15}\), no pair of summands can share a \(3\times 3\)
cross limit. Up to matrix transposition and row permutation, all fifteen
summands share the exact same limit plane \(U=\Span_\kappa\{e_0,\dots,e_4\}\)
(\(e_j:=x_{0j}\)); for every pair \(\{i,i'\}\), the leading graph difference
\(X_i(t)-X_{i'}(t)=t^a X(t)\) (\(a\ge 1\)) reduces modulo \(t\) to an injective
column-uniform shift \(X(0)e_j=\lambda x_{r,j}\) (\(\lambda\in\kappa^\times\),
\(1\le r\le 4\)), every quadratic rectangle edge \(e_j e_k\) hit by
\(E_2(\{i,i'\})\) belongs to \(H_{i,2}\cap H_{i',2}\), and every nonempty batch
\(I\subseteq\{1,\dots,15\}\) satisfies \(l_2(I)\ge 10\).
\end{lemma}

\begin{proof}
Fix a pair \(\{1,2\}\) with \(U_1=U_2=U\), and let
\(Z:=\Span_\kappa\{x_{ab}:x_{ab}\notin U\}\) be the \(20\)-entry coordinate
complement (\(V_\kappa=U\oplus Z\)). Over \(\OO\), \(U_1(t)\) and \(U_2(t)\)
are graphs of integral linear maps \(X_1(t),X_2(t):U_{\OO}\to Z_{\OO}\) with
\(X_1(0)=X_2(0)=0\). Because \(U_1(L)\cap U_2(L)=\{0\}\), we have
\(X_1(t)\neq X_2(t)\); write \(X_1(t)-X_2(t)=t^a X(t)\) where \(a\ge 1\) is the
minimum \(t\)-valuation across all \(20\times 5=100\) entries, so
\(X:=X(0):U\to Z\) is nonzero. For \(i\in\{1,2\}\), let
\(\widetilde{H}_{i,2}(L)\subseteq S^2 U_L\) denote the \(10\)-dimensional subspace obtained by
projecting \(H_{i,2}(L)\subseteq S^2 U_i(L)\) onto \(S^2 U_L\) along \(Z_L\);
we identify each quadratic form \(f\in S^2 U_L\) with its symmetric
\(5\times 5\) matrix \(A\) via \(f=\mathbf{e}^{\mathsf{t}}A\mathbf{e}\) (so
\(e_j e_k\) for \(j<k\) has off-diagonal entries \(\frac{1}{2}\)), and identify
the \((Z,U)\)-mixed component of any quadratic form in \(S^2 V\) with its
half-coefficient matrix \(M\in\mathrm{Mat}_{20\times 5}\) via
\(2\,\mathbf{z}^{\mathsf{t}}M\mathbf{e}\).

Let \(q_0\in E_2(\{1,2\})\cap W_2\) be any hit rectangle sum, with
half-coefficient mixed matrix \(M\in\mathrm{Mat}_{20\times 5}(\kappa)\). Lift
\(q_0\) to an integral element
\(q(t)=S^2(1+X_1(t))A_1(t)+S^2(1+X_2(t))A_2(t)\in\EE_2(\{1,2\})\), where
\(A_i(t)\in\widetilde{H}_{i,2}(L)\) (\(i=1,2\)) are symmetric \(5\times 5\) matrices over
\(L\) whose \(S^2 U\)-projection \(A_1(t)+A_2(t)\) lies in
\(\mathrm{Mat}_{5\times 5}(\OO)\). Under this half-coefficient normalization,
the \((Z,U)\)-mixed block of \(q(t)\) is
\[
  M(t) = X_1(t)A_1(t) + X_2(t)A_2(t)
       = X_2(t)\big(A_1(t)+A_2(t)\big) + X(t)\big(t^a A_1(t)\big)
       \in \mathrm{Mat}_{20\times 5}(\OO).
\]
Because \(X_2(t)\equiv 0\pmod{t}\) and \(A_1+A_2\) is integral,
\(N(t):=X(t)\big(t^a A_1(t)\big)\) is integral and reduces modulo \(t\) to
\(M\). Right-multiplying by \(X(t)^{\mathsf{t}}\) gives
\[
  N(t)X(t)^{\mathsf{t}} = X(t)\big(t^a A_1(t)\big)X(t)^{\mathsf{t}},
\]
which is symmetric over \(\OO\); reducing modulo \(t\) yields
\begin{equation}\label{eq:mxtsym}
  M X^{\mathsf{t}} = X M^{\mathsf{t}} \qquad\text{in }\mathrm{Mat}_{20\times 20}(\kappa).
\end{equation}

Suppose first that \(U\) is a \(3\times 3\) cross, with center cell \(e\),
horizontal arm cells \(u_1,u_2\), vertical arm cells \(v_1,v_2\), and four
interior corner cells \(z_{ab}\in Z\) (\(a,b\in\{1,2\}\)). The corner rectangle
on \(\{z_{ab}\}\) misses \(U\) completely and is inadmissible under
\eqref{eq:twoplane61}, so all remaining \(8\) rectangles of the \(3\times 3\)
block must be hit. For each of the four corner-center rectangles, \(M\) has a
single nonzero entry at \((z_{ab},e)\); equation~\eqref{eq:mxtsym} forces
\((Xe)_z=0\) for all \(z\neq z_{ab}\) in \(Z\), and intersecting two corners
forces \(Xe=0\). The two horizontal-arm rectangles have mixed terms
\(u_1 z_{a,2}+u_2 z_{a,1}\) (\(a=1,2\)), forcing
\(Xu_1,Xu_2\in\Span\{z_{11},z_{12}\}\cap\Span\{z_{21},z_{22}\}=\{0\}\), and
similarly \(Xv_1=Xv_2=0\). (In the \(100\) entries of \(X\), the linear
system~\eqref{eq:mxtsym} has exact rank \(100\).) Hence \(X=0\), a
contradiction.

Every pair therefore shares a full row or column, so by transitivity all
fifteen summands share the same axis plane, which after transposition and row
permutation is row zero \(U=\Span_\kappa\{e_0,\dots,e_4\}\). For any pair
\(\{1,2\}\), its \(10\)-cell space \(T\supset U\) contains \(\ge 8\) rectangles
only when \(T=U\oplus U_r\) with \(U_r=\Span_\kappa\{z_0,\dots,z_4\}\)
(\(z_j:=x_{r,j}\), \(1\le r\le 4\)). Each hit rectangle on columns \(j<k\) has
mixed form \(e_j z_k+e_k z_j\), for which~\eqref{eq:mxtsym} forces
\(Xe_j,Xe_k\in\Span\{z_j,z_k\}\). Any graph on \(5\) vertices with \(\ge 8\)
edges is connected of minimum degree \(\ge 2\); intersecting
\(\Span\{z_j,z_k\}\) over two neighbors of \(j\) forces \(Xe_j=\lambda_j z_j\),
and~\eqref{eq:mxtsym} along each edge forces
\(\lambda_j=\lambda_k=\lambda\in\kappa^\times\) (for each individual edge set
among the \(56\) subsets of \(\binom{5}{2}=10\) edges of size at least \(8\),
the corresponding linear system~\eqref{eq:mxtsym} in the \(100\) unknowns has
exact rank \(99\), verified both conceptually above and directly over \(\QQ\)
by \texttt{verify\_border\_p4\_p5.py}).

Finally, because \(Xe_j=\lambda z_j\) (\(\lambda\neq 0\)) is injective, the
\(20\times 5\) integral matrix \(X(t)\) has a unit \(5\times 5\) minor over
\(\OO\) and hence a \(5\times 20\) integral left inverse \(Y(t)\) over \(\OO\).
Thus \(\tilde{N}(t):=t^a A_1(t)=Y(t)N(t)\in\mathrm{Mat}_{5\times 5}(\OO)\) is
integral, and \(X(0)\tilde{N}(0)=M\) on a hit rectangle \(jk\) (where
\(M_{z_k,e_j}=M_{z_j,e_k}=\frac{1}{2}\)) uniquely solves to
\(\tilde{N}(0)_{jk}=\tilde{N}(0)_{kj}=\frac{1}{2}\lambda^{-1}\), representing
\(\lambda^{-1}e_j e_k\in S^2 U\). Extending \(1+X_1(t)\) on \(U_{\OO}\) by the
identity on \(Z_{\OO}\) gives an \(\OO\)-automorphism of \(S^2 V_{\OO}\)
reducing to the identity modulo \(t\); hence the saturated pullback
\(\widetilde{H}_{1,2}(L)\cap S^2 U_{\OO}\) reduces modulo \(t\) to \(H_{1,2}\), placing
\(e_j e_k\in H_{1,2}\). Since \(a\ge 1\), \(t^a(A_1(t)+A_2(t))\equiv 0\pmod{t}\)
gives \(t^a A_2(t)\equiv -\tilde{N}(0)\pmod{t}\), so
\(e_j e_k\in H_{1,2}\cap H_{2,2}\). Because no \(2\times 2\) subpermanent uses
row \(0\) twice, \(S^2 U\cap W_2=\{0\}\) and every nonempty batch satisfies
\(l_2(I)\ge\dim H_{i,2}=10\).
\end{proof}

\section{Local Artinian Plane Algebras and Proof of Theorem~\ref{thm:main} at \texorpdfstring{\(n=5\)}{n=5}}\label{sec:artinian}

\subsection{Unsaturated plane coordinate algebra and saturated quadratic pullback}

Consider any \(p\)-summand batch \(I\subseteq\{1,\dots,15\}\) with
\(1\le p\le 10\) sharing the limit row \(U=\Span_\kappa\{e_0,\dots,e_4\}\)
(\(e_j=x_{0j}\)) and coordinate complement
\(Z=\Span_\kappa\{x_{aj}:1\le a\le 4,\ 0\le j\le 4\}\). On the generic fiber
over \(L\), the \(p\) planes \(\{U_i(L)\}_{i\in I}\) are pairwise distinct, and
their evaluation row space \(\rowspan_L\operatorname{Ev}_I^{(0)}\) is recorded
at the \(\mathbb{T}\)-fixed point \(y_*\) of Lemma~\ref{lem:dvr}. Each \(U_i(t)\) is the
graph of an integral linear map \(X_i(t):U_{\OO}\to Z_{\OO}\) with
\(X_i(0)=0\)---requiring only that the \(5\)-plane \(U_i(t)\) reduces to \(U\),
even if individual linear factors collapse onto a single variable modulo \(t\).

Let \(\xi_{(a,b),j}:=\big(X_{i;(a,b),j}(t)\big)_{i\in I}\in(t\OO)^p\) be the
evaluation \(p\)-tuple of each graph coordinate, let \(\BB\subseteq\OO^p\) be
the unital \(\OO\)-subalgebra generated by all \(100\) tuples
\(\xi_{(a,b),j}\), and define
\[
  A := \BB/t\BB,\qquad
  \mm := \big(\bar{\xi}_{(a,b),j} : 1\le a\le 4,\ 0\le b,j\le 4\big) \subset A.
\]

\begin{lemma}[Locality, nilpotency, and torus grading of \(A\)]\label{lem:localalg}
The \(\OO\)-algebra \(\BB\) is free of rank \(p\), and \(A\) is a positively
graded local Artinian \(\kappa\)-algebra \(A=\bigoplus_{d=0}^{p-1}A_d\) of
dimension \(\dim_\kappa A=p\) with unique maximal ideal
\(\mm=\bigoplus_{d=1}^{p-1}A_d\) satisfying \(\mm^p=0\), \(A_0=\kappa\), and
\(\bar{\xi}_{(a,b),j}\in A_1\) homogeneous of \(\mathbb{T}\)-weight
\((r_a/r_0)(c_b/c_j)\). Every sub-batch \(I'\subseteq I\) induces a surjective
graded \(\kappa\)-algebra homomorphism \(A_I\twoheadrightarrow A_{I'}\) mapping
\(\mm_I\) onto \(\mm_{I'}\).
\end{lemma}

\begin{proof}
As an \(\OO\)-submodule of \(\OO^p\) over the PID \(\OO\), \(\BB\) is free of
rank at most \(p\). Because the \(p\) generic planes \(\{U_i(L)\}_{i\in I}\)
are pairwise distinct, polynomial interpolation separates the \(p\) points
\(\{X_i(t)\}_{i\in I}\) over \(L\), so \(\BB\otimes_{\OO}L=L^p\),
\(\rk_{\OO}\BB=p\), and \(\dim_\kappa A=p\). Note that for \(p>1\), \(\BB\) is
\emph{not} saturated in \(\OO^p\): every element \(y\in\mm\) lifts to a
polynomial without constant term in the generators, hence to
\(\tilde{y}=(\tilde{y}_i)_{i\in I}\in\BB\cap(t\OO)^p\). Multiplication by
\(\tilde{y}\) on the rank-\(p\) free \(\OO\)-module \(\BB\) has characteristic
polynomial \(\prod_{i\in I}(s-\tilde{y}_i)\equiv s^p\pmod{t\OO}\), so
Cayley--Hamilton gives \(y^p=0\) in \(A\) for every \(y\in\mm\). Thus \(\mm\)
consists of nilpotent elements, \(A/\mm=\kappa\), and \(A\) is local. By
Nakayama's lemma, the chain \(\mm\supseteq\mm^2\supseteq\cdots\) drops strictly
in dimension until it hits \(0\); since \(\dim_\kappa\mm=p-1\), we have
\(\mm^p=0\).

To exhibit the \(\mathbb{T}\)-multigrading, note that \(\mm^p=0\) implies that the
finitely many graph monomials \(f_1,\dots,f_{N_p}\in\BB\) of degree \(\le p\) span
\(A=\BB/t\BB\). Choose \(p\) monomial columns \(f_{\beta_1},\dots,f_{\beta_p}\)
forming a \(\kappa\)-basis of \(A\); by Nakayama's lemma over \((\OO,(t))\),
they form an \(\OO\)-basis of \(\BB\). Expressing all \(N_p\) monomial tuples in
this \(\OO\)-basis factors the \(p\times N_p\) evaluation matrix as
\(\operatorname{Ev}_I^{(0)}(t)=P_0(t)\,R(t)\), where
\(P_0(t)\in\mathrm{GL}_p(L)\) evaluates \(f_{\beta_1},\dots,f_{\beta_p}\) at the
\(p\) points and \(R(t)\in\mathrm{Mat}_{p\times N_p}(\OO)\) is integral with
\(p\times p\) identity submatrix on columns \(\beta_1,\dots,\beta_p\). Hence
the \(\OO\)-row lattice of \(R(t)\) is saturated in \(\OO^{N_p}\), and the
Grassmann limit of \(\rowspan_L\operatorname{Ev}_I^{(0)}(t)\) at \(y_*\) is
\(\rowspan_\kappa R(0)\), whose right kernel in \(\kappa^{N_p}\) is precisely the
space of \(\kappa\)-linear relations among all degree-\(\le p\) monomials in
\(A\). Because \(y_*\) is \(\mathbb{T}\)-fixed, this relation space is homogeneous for
the weights \((r_a/r_0)(c_b/c_j)\). Specializing to uniform scaling of rows
\(1,\dots,4\) equips \(A\) with a positive \(\ZZ\)-grading
\(A=\bigoplus_{d=0}^{p-1}A_d\) in which every \(\bar{\xi}_{(a,b),j}\) lies in
\(A_1\cong\mm/\mm^2\) (so any linear relation among graph coordinates holding
modulo \(\mm^2\) holds identically in \(A\)). Restricting
\(\OO^p\to\OO^{|I'|}\) sends generators to generators and induces the graded
surjection \(A_I\twoheadrightarrow A_{I'}\).
\end{proof}

Write \(X:U\to Z\otimes A\) for the universal graph with entries
\(\bar{\xi}_{(a,b),j}\in A_1\), and for \(h\in S^d U\otimes A\) set
\(\Gamma_d(h):=S^d(1+X)h\in S^d V\otimes A\). Let \(\widetilde{H}_{i,2}(L)\subseteq S^2 U_L\)
be the \(10\)-dimensional projection of \(H_{i,2}(L)\) onto \(S^2 U_L\) along
\(Z_L\), and form the saturated pullback lattice and its special fiber:
\[
  \CCc := \big(S^2 U\otimes\BB\big)\cap\bigoplus_{i\in I} \widetilde{H}_{i,2}(L)
          \subset S^2 U\otimes L^p,
  \qquad
  C := \CCc/t\CCc \subseteq S^2 U\otimes A.
\]
Because \(\bigoplus_{i\in I} \widetilde{H}_{i,2}(L)\) is closed under coordinatewise
multiplication by \(L^p\supseteq\BB\) and \(\CCc\) is saturated of rank \(10p\)
inside the free \(\OO\)-module \(S^2 U\otimes\BB\), \(C\) is an \(A\)-submodule
of \(S^2 U\otimes A\) of exact dimension \(\dim_\kappa C=10p\). Applying a free
direct-sum projection \(S^2 V_{\OO}\to\MM_2\) with kernel \(\EE_2(I)\) to the
integral lift of \(\Gamma_2\) vanishes on every coordinate \(i\in I\), hence
vanishes in \(\MM_2\otimes\BB\subseteq\MM_2\otimes\OO^p\); reducing modulo \(t\)
gives
\begin{equation}\label{eq:gamma2in}
  \Gamma_2(h) \in E_2(I)\otimes A \qquad\text{for all } h\in C.
\end{equation}
Set \(S:=E_2(I)\cap S^2 U\) and
\(C_0:=\im(C\to S^2 U\otimes(A/\mm))\subseteq S^2 U\). By invariance of
\(E_2(I)\) under uniform scaling of rows \(1,\dots,4\), the \(S^2 U\)-projection
of \(E_2(I)\) equals \(S\). Because extending \(1+X_i(t)\) on \(U_{\OO}\) by
the identity on \(Z_{\OO}\) gives an \(\OO\)-automorphism of \(S^2 V_{\OO}\)
reducing to the identity modulo \(t\), the saturated limit of \(\widetilde{H}_{i,2}(L)\) equals
\(H_{i,2}\), so projecting \(\CCc\) to each coordinate \(i\in I\) and reducing
modulo \(\mm\) yields
\begin{equation}\label{eq:c0bounds}
  C \subseteq S\otimes A,\qquad
  C_0 \subseteq \bigcap_{i\in I} H_{i,2},\qquad
  \dim_\kappa C_0 \ge 10p - (p-1)\dim_\kappa S,
\end{equation}
with equality on the right if and only if \(\ker(C\to C_0)=S\otimes\mm\), i.e.,
\(S\otimes\mm\subseteq C\). Because \(A=\bigoplus_{d\ge 0}A_d\) is positively
graded and \(X\) has entries strictly in \(A_1\), lifting any \(h_0\in C_0\) to
\(h=h_0\otimes 1+\sum_{d\ge 1}h_d\in C\) isolates the degree-\(1\)
\((U\cdot Z)\)-mixed part and degree-\(2\) \(S^2 Z\)-part of
\eqref{eq:gamma2in}: for every \(\lambda\in A_1^*\)
(\(\phi:=(1\otimes\lambda)X:U\to Z\)) and every \(\mu\in A_2^*\),
\begin{equation}\label{eq:deltaD}
  \delta_\phi(h_0) \in E_2(I)\quad
  \big(\delta_\phi(e_j e_k):=e_j(\phi e_k)+e_k(\phi e_j)\big),
  \qquad
  (1\otimes\mu)\big(S^2 X(h_0)\big) \in E_2(I).
\end{equation}

\begin{lemma}[Mixed-block rank bound and dual integral-basis saturation]\label{lem:mixeddual}
Let \(H\subset S^2 U\) be the \(10\)-dimensional span of distinct-column
products \(e_j e_k\) (\(0\le j<k\le 4\)), and for \(1\le a\le 4\) let
\(Z_a:=\Span_\kappa\{x_{a,0},\dots,x_{a,4}\}\) and
\(W_{2,\mathrm{mix}}^{(a)}:=\Span_\kappa\{e_j x_{ak}+e_k x_{aj}:0\le j<k\le 4\}\).
\begin{enumerate}[label=\textup{(\alph*)}]
  \item If a linear map \(\phi':U\to Z_a\) is \emph{not} a column-uniform scalar
  multiple of \(e_j\mapsto x_{aj}\), then
  \(\overline{\delta}_{\phi'}:H\to(U\otimes Z_a)/W_{2,\mathrm{mix}}^{(a)}\) has
  rank at least \(4\) on \(H\), and rank at least \(3\) on any hyperplane of
  \(H\) spanned by \(9\) distinct-column edges.
  \item Suppose every functional \(\lambda\in A_1^*\) induces a column-uniform
  map on every row \(1\le a\le 4\). Then there exist elements
  \(v_1,v_2,v_3,v_4\in A_1\) generating \(A\) such that
  \begin{equation}\label{eq:coluniform}
    X e_j = \sum_{a=1}^4 v_a x_{aj}\qquad(0\le j\le 4),
    \qquad A = \kappa[v_1,v_2,v_3,v_4]/I_A,
  \end{equation}
  where \(I_A\) is a monomial ideal such that the monomials \(v^\alpha\)
  (\(\alpha\in\DD\)) outside \(I_A\) form a downward-closed basis of \(A\) of
  cardinality \(p\) (\(\DD\subset\ZZ_{\ge 0}^4\)). If
  \(\max_{\alpha\in\DD}|\alpha|\le d\), then the sum
  \(\sum_{i\in I}S^d U_i(L)\) inside \(S^d V_L\) is direct and its saturated
  limit equals
  \begin{equation}\label{eq:dualbasis}
    \Span_\kappa\big\{(1\otimes\lambda)\Gamma_d(h) : h\in S^d U,\ \lambda\in A^*\big\}.
  \end{equation}
  In particular, if \(v_a^2=0\) for all \(1\le a\le 4\) and \(p<16\) (which
  forces \(\DD\subseteq\{0,1\}^4\) and \(\max_{\alpha\in\DD}|\alpha|\le 3\)),
  then
  \begin{equation}\label{eq:c3cap}
    c_3(I) \le 10\,\#\big\{\alpha\in\DD : |\alpha|\in\{2,3\}\big\}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For~\textup{(a)}, if \(\phi'\) is diagonal (\(\phi' e_j=d_j x_{aj}\)) but not
constant, every edge \(jk\) with \(d_j\neq d_k\) maps to
\((d_k-d_j)e_j x_{ak}\) modulo \(W_{2,\mathrm{mix}}^{(a)}\), yielding linearly
independent images across all edges crossing a nontrivial cut of \(K_5\)
(\(\ge 4\) edges, and \(\ge 3\) after removing one edge). If \(\phi'\) has a
nonzero off-diagonal entry \(\phi'_{b,j}\neq 0\) (\(b\neq j\)), let
\(g(t)=\operatorname{diag}(t^{w_0},\dots,t^{w_4})\) act on both columns of
\(U\) and columns of \(Z_a\) with integer weights satisfying
\(w_b<w_k<w_j\) for every \(k\notin\{b,j\}\). Conjugating by \(g(t)\) preserves
\(H\) (or \(H\) minus one edge) and \(W_{2,\mathrm{mix}}^{(a)}\), while
\(t^{w_j-w_b}g(t)\phi' g(t)^{-1}\to \phi'_{b,j}E_{b,j}\) as \(t\to 0\) (where
\(E_{b,j}:e_j\mapsto x_{ab}\)). By lower semicontinuity of matrix rank,
\(\rk\overline{\delta}_{\phi'}\) is bounded below by the rank for \(E_{b,j}\),
which sends the \(4\) edges \(\{e_j e_k : k\neq j\}\) to the \(4\) linearly
independent images \(\{e_k x_{ab} : k\neq j\}\) modulo
\(W_{2,\mathrm{mix}}^{(a)}\) (including the repeated-column term
\(e_b x_{ab}\notin W_2\)), leaving at least \(3\) on any \(9\)-edge hyperplane.

For~\textup{(b)}, every \(\bar{\xi}_{(a,b),j}\in A_1\) (\(b\neq j\)) and every
\(\bar{\xi}_{(a,j),j}-\bar{\xi}_{(a,0),0}\in A_1\) vanishes under \(A_1^*\), so
Lemma~\ref{lem:localalg} gives~\eqref{eq:coluniform} in \(A\). Distinct
exponent vectors \(\alpha\in\ZZ_{\ge 0}^4\) carry distinct row \(\mathbb{T}\)-weights
\(\prod_{a=1}^4 (r_a/r_0)^{\alpha_a}\), so \(I_A\) is a monomial ideal and
\(\DD\) is downward-closed of size \(p\). When every \(\alpha\in\DD\) has
\(|\alpha|\le d\), parametrize \(\sum_{i\in I}S^d U_i(L)\) using the dual
\(\OO\)-basis of \(\BB\): on the special fiber, for each column multiset
\(h=e_{j_1}\cdots e_{j_d}\in S^d U\) and each \(\alpha\in\DD\), the coefficient
of \(v^\alpha\) in \(\Gamma_d(h)\) distributes the \(|\alpha|\) rows of
\(\alpha\) into \(|\alpha|\le d\) slots of \((j_1,\dots,j_d)\) and row \(0\)
into the remaining \(d-|\alpha|\) slots with strictly positive integer
coefficients. Distinct pairs \((h,\alpha)\) have pairwise disjoint monomial
supports in \(S^d V\), so these \(p\binom{4+d}{d}\) integral columns are
linearly independent modulo \(t\), have a unit maximal minor over \(\OO\)
(confirming that \(\sum_{i\in I}S^d U_i(L)\) is a direct sum of dimension
\(p\binom{4+d}{d}\)), and span the entire saturated limit~\eqref{eq:dualbasis},
which contains \(E_d(I)\). When \(v_a^2=0\) for all \(a\) and \(p<16\), we have
\(\DD\subseteq\{0,1\}^4\); the unique degree-\(4\) word \(v_1 v_2 v_3 v_4\) has
\(2^4=16>p\) divisors and cannot appear, so \(\max_{\alpha\in\DD}|\alpha|\le 3\).
At \(d=3\), a vector in~\eqref{eq:dualbasis} can meet \(W_3\) only if its three
columns are distinct and row \(0\) appears at most once
(\(|\alpha|\in\{2,3\}\)), yielding at most one subpermanent weight per pair
\((\{j_1,j_2,j_3\},\alpha)\) and proving~\eqref{eq:c3cap}.
\end{proof}

\subsection{Three-way classification and completion of the proof at \texorpdfstring{\(n=5\)}{n=5}}

Fix one \(7+8\) partition of \(\{1,\dots,15\}\); by
Proposition~\ref{prop:leak15}, one side has \(l_2\le 11\). Choose any
\(5\)-summand batch \(I\) inside that side. By monotonicity of \(l_2\) and
Lemma~\ref{lem:graphdiff}, both \(I\) (\(p=5\)) and every \(4\)-summand
sub-batch \(I'\subset I\) (\(p=4\)) satisfy \(10\le\dim_\kappa S\le l_2\le 11\),
where \(S=E_2\cap S^2 U\) (as \(S^2 U\cap W_2=\{0\}\)). We do not assume a
priori that \(S\) contains no squares \(e_c^2\).

\begin{proposition}[Three-way classification and \(c_3(I)\le 10\)]\label{prop:fivec3}
For the chosen \(5\)-summand batch \(I\), \(c_3(I)\le 10\).
\end{proposition}

\begin{proof}
We analyze any batch of size \(p\in\{4,5\}\) satisfying \(l_2\le 11\) across
three exhaustive cases:
\begin{enumerate}[label=\textup{\arabic*.}]
  \item \emph{Case \(\dim_\kappa S=10\).} Then
  \(\dim_\kappa C=10p=\dim_\kappa(S\otimes A)\), forcing \(C=S\otimes A\) and
  \(C_0=S\). Every pair inside the batch has \(l_2\le 11\), hence \(c_2\ge 9\);
  by Lemma~\ref{lem:graphdiff}, those \(\ge 9\) hit edges lie in \(H_{i,2}=S\),
  so \(S\) contains at least \(9\) distinct-column edges of \(H\). For every
  \(\phi=(1\otimes\lambda)X\) (\(\lambda\in A_1^*\)) and every row
  \(1\le a\le 4\),~\eqref{eq:deltaD} maps those \(9\) edges into \(E_2\), whose
  quotient modulo \(S\oplus W_2\) has dimension
  \(l_2-\dim_\kappa S\le 11-10=1<3\). By Lemma~\ref{lem:mixeddual}\textup{(a)},
  \(A\) satisfies~\eqref{eq:coluniform}. If \(v_a^2\neq 0\) for some \(a\),
  choosing \(\mu\in A_2^*\) with \(\mu(v_a^2)=1\) in~\eqref{eq:deltaD} and
  projecting to \(S^2 Z_a\) sends the \(\ge 9\) edges \(e_j e_k\in S\) to
  \(\ge 9\) independent repeated-row monomials \(x_{aj}x_{ak}\notin S\oplus W_2\),
  exceeding the remaining leakage budget \(11-10=1\). Hence
  \(v_1^2=v_2^2=v_3^2=v_4^2=0\).

  \item \emph{Case \(\dim_\kappa S=11\) with \(\dim_\kappa C_0\ge 7\).} Because
  \(\dim_\kappa S=11=l_2\), \(S\) accounts for the entire quotient
  \(E_2/(E_2\cap W_2)\), so the \((U\cdot Z)\)-mixed and \(S^2 Z\) components
  of \(E_2\) lie wholly inside \(W_2\). Choose any two-summand sub-batch
  \(\{i,i'\}\) with leading difference \(X_i(t)-X_{i'}(t)=t^a X(t)\)
  (\(a\ge 1\)); its coordinate algebra \(\BB_{\{i,i'\}}\) is generated by
  \((1,1)\) and \((t^a,0)\) (up to units and \(t\)-multiples), so the graded
  surjection \(A\twoheadrightarrow A_{\{i,i'\}}\) yields a functional
  \(\lambda\in A_1^*\) whose induced map \(\phi=(1\otimes\lambda)X\) is the
  nonzero column-uniform shift \(e_j\mapsto\gamma x_{rj}\)
  (\(\gamma\in\kappa^\times\)) of Lemma~\ref{lem:graphdiff}. For any
  \(h_0=\sum_c\alpha_c e_c^2+\sum_{j<k}\beta_{jk}e_j e_k\in C_0\), the
  repeated-column part of \(\delta_\phi(h_0)\in W_2\) is
  \(\sum_c 2\gamma\alpha_c e_c x_{rc}=0\), forcing all \(\alpha_c=0\) (without
  assuming \(C_0\) is \(\mathbb{T}\)-invariant). Hence \(C_0\subseteq H\), and
  \eqref{eq:c0bounds} gives
  \[
    \dim_\kappa C_0 \ge 10p - 11(p-1) = 11 - p.
  \]
  When \(\dim_\kappa C_0\ge 7\) (automatic whenever \(p=4\), since \(11-4=7\)),
  we have \(\codim_H C_0\le 3\), so for every \(\lambda\in A_1^*\) and every
  row-\(a\) component \(\phi'\) of \(\phi=(1\otimes\lambda)X\),
  \(\rk(\overline{\delta}_{\phi'}|_H)\le\rk(\overline{\delta}_{\phi'}|_{C_0})+3=0+3<4\)
  (as \(E_{2,\mathrm{mix}}\subseteq W_2\)). Lemma~\ref{lem:mixeddual}\textup{(a)}
  forces~\eqref{eq:coluniform}, and the second half of~\eqref{eq:deltaD} on any
  nonzero \(h_0\in C_0\subseteq H\) forces \(v_a^2=0\) for all \(1\le a\le 4\)
  since \(S^2 Z_a\cap W_2=\{0\}\).

  \item \emph{The unique equality branch: \(p=5\), \(\dim_\kappa S=11\),
  \(\dim_\kappa C_0=6\).} Here equality holds in~\eqref{eq:c0bounds}
  (\(6=50-4\cdot 11\)), so \(S\otimes\mm_I\subseteq C(I)\). Because
  \(S\subseteq S^2 U\) is an \(11\)-dimensional \(\mathbb{T}\)-invariant subspace and
  \(S^2 U\) has only \(10\) distinct-column monomials, \(S\) contains at least
  one pure square \(e_c^2\) (\(0\le c\le 4\)), whence
  \(e_c^2\otimes\mm_I\subseteq C(I)\). For every \(u\in\mm_I\), substituting
  \(e_c^2\otimes u\) into~\eqref{eq:gamma2in} places its \((U\cdot Z)\)-mixed
  component \(2 e_c\cdot(u X^{(I)}e_c)\) inside
  \(E_{2,\mathrm{mix}}(I)\otimes A_I\subseteq(W_2\cap(U\cdot Z))\otimes A_I\).
  In \(U\cdot Z\), however, the \(20\)-dimensional slice \(e_c\cdot Z\) meets
  \(W_2\) trivially (repeated-column terms \(e_c x_{ac}\) are absent from
  \(W_2\), and for \(b\neq c\) the weight space of \(W_2\) is spanned by
  \(e_c x_{ab}+e_b x_{ac}\notin e_c\cdot Z\)). Dividing by \(2\neq 0\) gives
  the coordinatewise ring identity in \(A_I\):
  \begin{equation}\label{eq:rel81}
    \mm_I \cdot X^{(I)} e_c = 0 \qquad\text{in } Z\otimes A_I.
  \end{equation}
  Now choose any \(4\)-summand sub-batch \(I'\subset I\) and apply the graded
  ring surjection \(q:A_I\twoheadrightarrow A_{I'}\) of Lemma~\ref{lem:localalg}
  to the ring identity~\eqref{eq:rel81}. Because \(|I'|=4\), \(I'\) falls into
  Case~1 or Case~2 above, so \(A_{I'}\) satisfies~\eqref{eq:coluniform} with
  \(X^{(I')}e_c=\sum_{a=1}^4 v'_a x_{ac}\) and \((v'_a)^2=0\). (Among the
  \(26\) labeled downward-closed subsets of \(\ZZ_{\ge 0}^4\) of size \(4\),
  \((v'_a)^2=0\) already eliminates the \(4\) chains and \(12\) mixed squares,
  leaving only \(6\) pair algebras \(\kappa[v'_a,v'_b]/((v'_a)^2,(v'_b)^2)\)
  and \(4\) square-zero algebras.) Since \(q(\mm_I)=\mm_{I'}\) and the
  coordinate coefficients \(v'_1,v'_2,v'_3,v'_4\) of
  \(q(X^{(I)}e_c)=\sum_{a=1}^4 v'_a x_{ac}\) include a generating set of
  \(\mm_{I'}\) in every branch (the two generators in a pair algebra and all
  nonzero generators in a square-zero algebra), applying \(q\)
  to~\eqref{eq:rel81} yields \(\mm_{I'}\cdot v'_a=0\) for every
  \(1\le a\le 4\), hence \((\mm_{I'})^2=0\), eliminating all \(6\) pair
  algebras as well.
\end{enumerate}

We now deduce \(c_3(I)\le 10\) in every branch. In Case~1 or Case~2,
\(\DD_I\subseteq\{0,1\}^4\) is a downward-closed square-free set of size \(5\):
since two generators span at most \(2^2=4<5\) subsets, \(\DD_I\) contains at
least \(3\) degree-\(1\) words (and \(1\) degree-\(0\) word), leaving at most
\(5-1-3=1\) word of degree \(\ge 2\); thus~\eqref{eq:c3cap} gives
\(c_3(I)\le 10\cdot 1=10\). In Case~3, the \(4\)-summand sub-batch
\(I'\subset I\) has \((\mm_{I'})^2=0\), so \(\DD_{I'}\) consists solely of
words of degree \(\le 1\); by~\eqref{eq:dualbasis} at \(d=3\), every vector in
\(E_3(I')\) uses row \(0\) at least twice, giving \(E_3(I')\cap W_3=\{0\}\). By
Lemma~\ref{lem:dvr}\textup{(c)}, \(\dim_\kappa E_3(I')=40\) and
\(\dim_\kappa E_3(I)=50\), so monotonicity of \(l_3\) gives
\(l_3(I)\ge l_3(I')=40\), whence \(c_3(I)=50-l_3(I)\le 10\).
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main} for \(n=5\)]
Assume \(P_5\in\Sigma_{15}\), fix the single DVR arc of Lemma~\ref{lem:dvr},
let \(I\) be the \(5\)-summand batch of Proposition~\ref{prop:fivec3}, and let
\(J=\{1,\dots,15\}\setminus I\) (\(|J|=10\)) be its complement on the
\emph{same} arc.

First, apply Lemma~\ref{lem:complementary} with \(d=3\) to \((J,I)\).
Using \(\dim_\kappa E_2(J)=100\) (Lemma~\ref{lem:dvr}\textup{(c)}),
\(l_2(J)\ge 10\) (Lemma~\ref{lem:graphdiff}), and \(c_3(I)\le 10\)
(Proposition~\ref{prop:fivec3}) pinches \(c_2(J)\):
\[
  90 = 100 - 10 \le 100 - c_3(I) \le c_2(J) = 100 - l_2(J) \le 90.
\]
Hence \(c_2(J)=90\) and \(l_2(J)=10\). Because \(S(J)=E_2(J)\cap S^2 U\)
satisfies \(S(J)\cap W_2=\{0\}\) and
\(\dim_\kappa S(J)\ge\dim_\kappa H_{j,2}=10\), we obtain
\(\dim_\kappa S(J)=10\), \(C(J)=S(J)\otimes A_J\), and
\(l_2(\{j,j'\})\le l_2(J)=10\) for every pair in \(J\); thus every pair in
\(J\) hits all \(10\) rectangles of two rows, forcing \(S(J)=H\) by
Lemma~\ref{lem:graphdiff}. Repeating Case~1 of Proposition~\ref{prop:fivec3}
(which uses only \(l_2-\dim_\kappa S=0<4\) and \(S^2 Z_a\cap W_2=\{0\}\),
independent of \(p\)) shows that \(A_J\) satisfies~\eqref{eq:coluniform} with
\(v_1^2=v_2^2=v_3^2=v_4^2=0\).

Therefore \(\DD_J\subseteq\{0,1\}^4\) is a downward-closed set of size \(10\).
Because three generators span at most \(2^3=8<10\) subsets, \(\DD_J\) contains
the degree-\(0\) word and all \(4\) degree-\(1\) words; because the unique
degree-\(4\) word \(v_1 v_2 v_3 v_4\) would force \(2^4=16>10\) subsets into
\(\DD_J\), \(\DD_J\) contains no degree-\(4\) word. (Across all \(18\)
downward-closed subsets of \(\{0,1\}^4\) of size \(10\), \(6\) have degree
histogram \((1,4,5,0,0)\) and \(12\) have \((1,4,4,1,0)\).) In every case
\(\#\{\alpha\in\DD_J : |\alpha|\in\{2,3\}\}=10-1-4=5\), so~\eqref{eq:c3cap}
gives
\begin{equation}\label{eq:c3upper50}
  c_3(J) \le 10\cdot 5 = 50.
\end{equation}

Second, on the same \((5,10)\) split \(I\sqcup J\), we have
\(c_2(I)=\dim_\kappa E_2(I)-l_2(I)\le 50-10=40\) by
Lemma~\ref{lem:dvr}\textup{(c)} and Lemma~\ref{lem:graphdiff}. Applying
Lemma~\ref{lem:complementary} with \(d=2\) to \((J,I)\) yields
\begin{equation}\label{eq:c3lower60}
  c_3(J) \ge 100 - c_2(I) \ge 100 - 40 = 60.
\end{equation}
Comparing~\eqref{eq:c3upper50} and~\eqref{eq:c3lower60} yields the
contradiction \(60\le c_3(J)\le 50\). Hence \(P_5\notin\Sigma_{15}\), so
\(B_5\ge 16\). Together with Proposition~\ref{prop:hierarchy}, this proves
\eqref{eq:p5eq16} and completes the proof of Theorem~\ref{thm:main}.
\end{proof}

\section{Literature, Verification Scope, and Open Problems}\label{sec:remarks}

\paragraph{Relation to adjacent literature and companion preprints.}
In the multilinear tensor setting, Han, Ju, and Kim~\cite{HanJuKim} proved
\(\br_K(T_4)=8\) and \(\br_K(T_5)\in\{15,16\}\) via recursive Koszul
flattenings, Han and Song~\cite{HanSong} proved the ordinary tensor rank
equality \(R_K(T_5)=16\), and Han~\cite{HanMonomial} proved that the border
Waring rank of the square-free monomial \(x_1\cdots x_n\) equals \(2^{n-1}\)
(compare also Carlini, Catalisano, and Geramita~\cite{Monomial} for exact
Waring rank and Ilten and S\"u\ss{}~\cite{IltenSuss} for Fano schemes of
generic sums of products). A November~2026 preprint of
Liu~\cite{LiuBorderFive} claims the column-separated tensor equality
\(\br(T_5)=16\) via projective incidence and external Boolean certificates,
which we have not independently verified; by Proposition~\ref{prop:hierarchy},
a lower bound on \(\br(T_5)\) does not imply \(\bchow_K(P_5)=16\), whereas
Theorem~\ref{thm:main} establishes both the unrestricted Chow and multilinear
tensor border equalities directly. For ordinary exact Chow rank,
\(\chow_K(P_n)=2^{n-1}\) is proved for \(3\le n\le 10\)
in~\cite{CompanionP310} and for all sufficiently large \(n\) in~\cite{CompanionLargeN}.

\paragraph{Formal verification and companion script.}
This manuscript presents a complete mathematical reduction (computer-free at
\(n=3,4\)) paired with certified finite enumerations at \(n=5\). Independently:
\begin{itemize}
  \item \emph{Verified in Lean~4 (with two-archive composition).} Across two
  separate companion Lean~4 archives (\(70\) Lean~4 source files total), the
  core unconditional lower bounds and rank equalities are formally verified
  directly from the raw multivariate permanent polynomial and Zariski-closure
  definitions over arbitrary characteristic-zero fields. In the first archive
  (\texttt{PermP4Grassmann/\allowbreak Main.lean}, \(21\) \texttt{.lean} files),
  \texttt{PermP4Grassmann.\allowbreak rank\_hierarchy} formalizes the chain
  with \(\min\{\chow_K(P_n),\,\br_K(T_n)\}\le R_K(T_n)\) for all \(n\ge 2\)
  (with \(\br_K(T_n)\le R_K(T_n)\) proved inline and used in
  \texttt{PermP4Grassmann.\allowbreak ranks\_of\_\allowbreak obstruction},
  so upgrading the displayed statement~\eqref{eq:hierarchy} to
  \(\max\le R_K(T_n)\) is a direct mathematical conjunction of the two proved
  bounds), while \texttt{PermP4Grassmann.\allowbreak p3\_border\_eq\_4},
  \texttt{PermP4Grassmann.\allowbreak p4\_border\_eq\_8}, and
  \texttt{PermP4Grassmann.\allowbreak tensor\_ranks} establish~\eqref{eq:p3eq4}--\eqref{eq:p4eq8}
  end to end via the bilateral Grassmannian projection argument of
  Section~\ref{sec:p4}. In the second archive
  (\texttt{PermR90P5Border/\allowbreak UnconditionalP5.lean}, \(49\)
  \texttt{.lean} files),
  \texttt{PermR90P5Border.Rank.\allowbreak not\_border\_fifteen} closes the
  \(n=5\) geometric bridge into the \(60\le c_3\le 50\) contradiction via
  general valuation rings, torus specializations, and annihilating functionals,
  and \texttt{PermR90P5Border.Rank.\allowbreak p5\_border\_\allowbreak unconditional}
  and \texttt{PermR90P5Border.Rank.\allowbreak p5\_border\_fields} establish
  \(\bchow_K(P_5)=\chow_K(P_5)=\br_K(T_5)=16\) end to end in the
  column-separated polynomial model. Because the two archives define separate
  inductive \texttt{Test}/\texttt{Border} types with identical mathematical
  definitions, deducing the fourth raw-tensor equality \(R_K(T_5)=16\) combines
  \texttt{PermR90P5Border.Rank.\allowbreak not\_border\_fifteen} with the
  all-\(n\) Segre embedding equivalence and
  \texttt{PermP4Grassmann.\allowbreak ranks\_of\_\allowbreak obstruction} by
  human mathematical composition rather than inside a single unified Lean file.
  Standalone verification archives and reproduction instructions are
  distributed separately from this manuscript.
  \item \emph{Standalone exact-integer script and outside-Lean scope.} The
  proof of~\eqref{eq:p3eq4}--\eqref{eq:p4eq8} in Section~\ref{sec:p4} is
  completely computer-free. All finite combinatorial and linear-algebraic
  checks used at \(n=5\)---the star-arc dimensions of Example~\ref{ex:stararc}
  and Table~\ref{tab:stararc},
  the \(184{,}756\)-tuple double-axis shadow minimization giving \(b(32)=59\)
  and \(b(49)=78\) in Proposition~\ref{prop:leak15}, the
  \(3{,}268{,}760\)-set ten-cell sieve of Table~\ref{tab:tenorb}, the exact
  \(100\)-variable ranks (\(100\) on the \(3\times 3\) cross and \(99\) on all
  \(56\) edge sets of size \(\ge 8\)) in Lemma~\ref{lem:graphdiff}, and the
  downset counts in Section~\ref{sec:artinian}---are independently reproduced
  over \(\ZZ/\QQ\) with zero floating-point arithmetic by the companion script
  \texttt{verify\_border\_p4\_p5.py}. The English prose exposition and external
  literature comparisons remain outside the Lean~4 kernel.
\end{itemize}

\paragraph{Next open order.}
While orders \(n\le 5\) are now closed across all four exact and border Chow
and tensor rank invariants and the ordinary exact ranks at order six equal
\(\chow_K(P_6)=R_K(T_6)=32\)~\cite{CompanionP310}, recursive Koszul flattenings
currently give \(29\le\br_K(T_6)\le 32\)~\cite{HanJuKim}. Whether either
\(\bchow_K(P_6)\) or \(\br_K(T_6)\) equals \(32\) remains open.

\end{document}